\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.05in,includefoot]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,pdftitle={Counterexamples to Seven Conjectures in Ring Theory and Nonassociative Algebra},pdfauthor={}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title[Counterexamples to Seven Conjectures]{Counterexamples to Seven Conjectures in Ring Theory and Nonassociative Algebra}
\author{}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{January 2, 2027}
\subjclass[2020]{17A50, 17A36, 17B01, 17B55, 16L30, 16N20, 16U30, 03B25.}
\keywords{Relatively free algebras, universal theory, binary-Lie algebras, distributive rings, Jacobson radical, principal right ideals, relation modules}
\begin{document}
\begin{abstract}
We give counterexamples to seven assertions in ring theory and nonassociative algebra.
Finitely generated relatively free nonassociative algebras over finite fields need not be residually finite or Hopfian (Bahturin, recorded by 1982).
Decidability of the parameter-free universal theory of a field does not imply decidability of the parameter-free universal theory of a nonabelian free Lie algebra over that field (Kukin, 1993).
A binary-Lie algebra admitting a regular automorphism of finite order need not be solvable (Kuz'min, recorded by 1982).
A right distributive ring integral over its center need not be left distributive (Tuganbaev, 1993).
A finitely generated noncommutative domain need not be Jacobson semiprimitive (Beidar, recorded by 1982).
In a prime right principal ideal ring, a nonzero two-sided ideal need not be a finite product of prime ideals (Jategaonkar, 1970).
Finally, the relation module of a given free presentation of a Lie algebra of cohomological dimension two need not be free (Kukin, 1993).
\end{abstract}
\maketitle
\vspace{-2em}
\begingroup\small\setcounter{tocdepth}{1}
\let\originaltocsection\tocsection
\def\tocsection#1#2#3{\originaltocsection{#1}{#2}{#3%
  \ifcsname tocproblem#2\endcsname\space(Problem \csname tocproblem#2\endcsname)\fi}}
\expandafter\def\csname tocproblem2\endcsname{2.14}
\expandafter\def\csname tocproblem3\endcsname{3.48}
\expandafter\def\csname tocproblem4\endcsname{2.58}
\expandafter\def\csname tocproblem5\endcsname{3.78}
\expandafter\def\csname tocproblem6\endcsname{2.17}
\expandafter\def\csname tocproblem7\endcsname{2.38}
\expandafter\def\csname tocproblem8\endcsname{3.47}
\tableofcontents\endgroup
\vspace{-1.7em}
\section{Introduction}
The questions considered here are recorded in the first three parts of the \emph{Dniester Notebook} \cite{dn}. Its editions appeared in 1969, 1976, 1982 and 1993; the 1993 edition reproduces the first two parts of the 1982 edition and adds a third part. We use the numbering of the 1993 edition. A date referring to an edition indicates that the problem was recorded by that date; where an earlier original source can be identified, we give that source.

The first three problems concern free algebras and identities. Bahturin asked about residual finiteness and, failing that, the Hopfian property. One identity added to commutativity over a finite field gives a counterexample to both. For Kukin's problem on decidability, the relevant distinction is between the full first-order theory and the universal fragment in the pure Lie-ring language, in which no basis elements are named. The same Lie terms in any noncommuting pair supply the parameters required to encode polynomial arithmetic. The question of Kuz'min is formulated for binary-Lie algebras: every two elements generate a Lie algebra. This is a weaker condition than the Jacobi identity on the whole algebra, and the distinction is important to the action of a regular automorphism.

The next three questions concern associative rings. Tuganbaev considers when a distributive one-sided ideal lattice and integrality over the center imply distributivity on the other side. We use a square-zero extension with different actions on the two sides. Beidar asks about the Jacobson radical of a finitely generated domain. Our construction uses successive Hahn series division rings, with a finite generating set obtained by encoding coefficient and inverse data, followed by localization at elements of nonzero residue. The question of Jategaonkar originally concerns left principal ideal rings; taking opposite rings exchanges the two sides and reverses the factors in an ordered ideal product. A skew polynomial extension will give a principal right ideal domain with a nonfactorable two-sided ideal.

The final problem concerns the relation module associated with a free presentation of a Lie algebra. The cohomological dimension controls the projectivity of that module via a presentation resolution. The freeness question is sensitive to the presentation itself: we exhibit two finite free presentations of the same Lie algebra, both on the minimum number of generators, whose relation modules have different freeness properties.
\section{Free algebras over a finite field}\label{sec:214}

An algebra over a field is a vector space with a bilinear multiplication; in this section neither associativity nor an identity element is imposed. An algebra is \emph{Hopfian} if every surjective endomorphism is injective, and is \emph{residually finite} if each nonzero element has nonzero image under some homomorphism to a finite algebra.

Free algebras of finite rank in multihomogeneous varieties are Hopfian and residually finite-dimensional; over an infinite field, relative free algebras have the corresponding degree grading \cite[Section~3.2]{BahturinOlshanskii1988}. Bahturin asked, by 1982, whether finite-rank free algebras in an arbitrary variety over a finite field are residually finite or at least Hopfian \cite[Problem~2.14]{dn}. The following example gives a negative answer to both questions.

\begin{theorem}\label{thm:214}
There exists a finitely based variety of commutative algebras over $\mathbb F_2$ such that every relatively free algebra of positive finite rank in this variety is neither Hopfian nor residually finite.
\end{theorem}

\begin{proof}
Consider the unary terms
\[
 T(z)=zz,\qquad S(z)=z(zz).
\]
Let $\mathcal V$ be the variety of commutative $\mathbb F_2$-algebras satisfying the identity
\[
 S(T(z))=z.
\]
To construct a member of $\mathcal V$, let $V=\mathbb F_2[t]$ as a vector space and define a linear map $L:V\to V$ by
\[
 L(t^{2i})=t^{i+1}\quad(i\geq0),\qquad
 L(t)=0,\qquad
 L(t^{2i+1})=t^{i-1}\quad(i\geq1).
\]
Endow $V$ with the commutative bilinear multiplication
\[
 a\star b=L(ab),
\]
where $ab$ denotes ordinary polynomial multiplication. For $a=\sum_{i\geq0}c_it^i$ with $c_i\in\mathbb F_2$, ordinary polynomial multiplication gives $a^2=\sum_{i\geq0}c_it^{2i}$. Therefore the term functions with respect to $\star$ are
\[
 T_V(a)=L(a^2)=ta,\qquad
 S_V(a)=L(ta^2)=\sum_{i\geq1}c_it^{i-1}.
\]
In particular, $S_V(T_V(a))=a$ for all $a\in V$, so $V\in\mathcal V$, whereas $T_V(S_V(1))=0\ne1$. Here $1$ denotes the constant polynomial, not an identity for $\star$.

Let $F$ be the free algebra of rank $n\geq1$ in $\mathcal V$, with free generators $x_1,\dots,x_n$. The universal property defines an endomorphism $\phi$ of $F$ by
\[
 \phi(x_1)=T(x_1),\qquad
 \phi(x_i)=x_i\quad(2\leq i\leq n).
\]
Since $\phi(S(x_1))=S(T(x_1))=x_1$, the image of $\phi$ contains every free generator. Thus $\phi$ is surjective. Set
\[
 r=x_1-T(S(x_1)).
\]
The homomorphism $F\to V$ taking $x_1$ to the constant polynomial $1$ and the remaining generators to zero sends $r$ to $1$, whence $r\ne0$. On the other hand,
\[
 \phi(r)=T(x_1)-T(S(T(x_1)))=0.
\]
Consequently $F$ is not Hopfian.

If $h:F\to B$ is a homomorphism to a finite algebra, its image $C=h(F)$ belongs to $\mathcal V$. The functions $S_C,T_C:C\to C$ satisfy $S_C\circ T_C=\mathrm{id}_C$. Since $C$ is finite, $T_C$ is bijective, so $T_C\circ S_C=\mathrm{id}_C$ as well. It follows that $h(r)=0$. Thus the nonzero element $r$ vanishes in every finite homomorphic image of $F$.
\end{proof}

\section{Kukin's question on the universal theory of free Lie algebras}
\label{sec:d348}

Kukin asked whether decidability of the elementary, respectively universal, theory of a free Lie algebra over a field is equivalent to decidability of the corresponding theory of the field \cite[Problem~3.48, p.~52]{dn}. The elementary-theory problem has a history going back to Lavrov \cite{d348lavrov} and Baudisch \cite{d348baudisch}. Theorems~1 and~2 of Kryazhovskikh and Kukin \cite{d348kk} are formulated for the varieties of all nonassociative, commutative nonassociative and anticommutative nonassociative algebras; their introductory remark on p.~88 of the Russian original also announces an extension of the results in Sections~2--4 to free Lie and restricted Lie operator rings, in an expanded language with named generators and a subalgebra predicate. The proof for the three varieties in Section~2 compares bracketed monomials; the Jacobi identity creates additional relations between distinct bracketings. Decidability in the expanded language for a free Lie algebra would imply decidability of the corresponding sentences in its pure Lie-ring reduct. Thus the announced extension of the decidability assertion is incompatible with the characteristic-zero results discussed below. The first-order undecidability theorem of Kharlampovich and Myasnikov \cite[Theorem~5]{d348km1} answers the elementary-theory question negatively in characteristic zero. Their subsequent work \cite{d348km2} proves undecidability of equations with coefficients in a named free basis and constructs a polynomial-ring interpretation for rank at least three.

For Kukin's universal-theory question, we take the pure language of Lie rings, with operation symbols \(+,-,[\, ,\,]\) and the constant \(0\). In particular, neither the scalar field nor a free generating set is named.

\begin{theorem}\label{thm:d348}
Let \(K\) be a field of characteristic zero, and let \(L\) be a free Lie \(K\)-algebra of rank at least two. The universal theory of \(L\) in the language of Lie rings is undecidable. In particular, the free Lie algebra on two generators over \(\overline{\mathbb Q}\) has an undecidable universal theory, whereas the field \(\overline{\mathbb Q}\) has a decidable theory.
\end{theorem}

The argument adapts the polynomial-ring construction of \cite[Section~4]{d348km2}. First we construct a triple of elements from any noncommuting pair for which the required linear equations can be solved inside the subalgebra generated by the triple. This allows the parameters in the construction to be quantified existentially.

\subsection{Leading words and a triple of Lie terms}

Write \(L=\operatorname{Lie}_K(E)\), where \(E\) is a free generating set with a fixed total order. We realize \(L\) inside the free associative algebra \(T=K\langle E\rangle\), with bracket \(fg-gf\). The lexicographic order on words makes a proper prefix smaller than the word. A nonempty word is called a Lyndon word if it is smaller than every nonempty proper suffix. For \(f\in T\setminus\{0\}\), let \(\ell(f)\) be the lexicographically least word of maximal length occurring in \(f\). This choice of leading word is compatible with multiplication, since the split of a word of maximal product length into the two maximal factor lengths is fixed.

We use the classical triangularity theorem for the Lyndon basis \cite[Theorem~5.1]{d348reu}: the standard bracket of a Lyndon word \(w\) is a Lie polynomial with leading word \(w\) and leading coefficient \(1\), and these brackets form a homogeneous basis of \(L\). Here the standard bracket is defined recursively by splitting a Lyndon word into a prefix and its longest proper Lyndon suffix. In particular, the leading word of every nonzero element of \(L\) is Lyndon. If \(X<Y\) are Lyndon words, then \(XY\) is Lyndon, \(X<XY<Y\) and \(XY<YX\). Lyndon words are primitive and are the unique least words in their cyclic conjugacy classes. They have no nonempty proper prefix equal to a suffix, since such a suffix would be smaller than the whole word.

\begin{lemma}\label{lem:d348frame}
There are three fixed Lie terms \(a(u,v),b(u,v),c(u,v)\) such that, for every \(u,v\in L\) with \([u,v]\ne0\), their leading words have equal length, are distinct, and no nonempty proper suffix of one is a prefix of another, including itself.
\end{lemma}

\begin{proof}
Set \(U=u\) and \(V=[u,v]\). If \(u,v\) have the same leading word, for the purpose of computing their bracket subtract from \(v\) the scalar multiple of \(u\) that cancels that word. This leaves \(V\) unchanged and gives a nonzero second element with a different leader. Distinct Lyndon words do not commute as words: commuting words are powers of a common word, and each Lyndon word is primitive. Consequently the leading word of \(V\) is the lexicographically smaller of the two concatenations of the distinct leaders and has length strictly greater than that of \(\ell(U)\).

Denote the leaders of \(U,V\) in increasing order by \(X<Y\). Define
\[
 D=[U,V],\qquad
 P=[[D,U],[D,V]],\qquad
 Q=[[[D,U],V],D].
\]
When \(\ell(U)=X\), the successive leaders of
\[
 D,\quad [D,U],\quad [D,V],\quad [[D,U],V]
\]
are \(XY,XXY,XYY,XXYY\), respectively. The inequalities follow from the Lyndon concatenation rule just recalled; in particular, \(XXY<XYY\) and \(XXYY<XY\) since \(XYY<Y\). The two remaining leaders are
\[
 p=\ell(P)=XXYXYY,\qquad q=\ell(Q)=XXYYXY .
\]
These have the same length \(m=3|X|+3|Y|\) and satisfy \(p<q\), since after the common initial \(XXY\) the comparison is between \(XYY\) and \(YXY\), and \(XY<YX\). Interchanging \(U,V\) negates \(P\) and leaves \(Q\) unchanged: for the latter, use \([[D,U],V]=[[D,V],U]\), a consequence of the Jacobi identity and \([D,D]=0\). Thus the displayed leaders hold in both orders.

Consider three binary words on \(x<y\):
\[
 A=xxxyxxy,\qquad B=xxxyxyy,\qquad C=xxxyyxy.
\]
Each begins with \(xxx\), contains no other occurrence of \(xxx\), and ends in \(y\). Hence every proper suffix has at most two initial \(x\)'s before its first \(y\), so all three words are Lyndon. Let \(a,b,c\) be the respective standard brackets evaluated at \(x=P\), \(y=Q\). These are fixed terms in \(u,v\) only. Their leading words are \(A(p,q),B(p,q),C(p,q)\), where the notation denotes substitution of \(p,q\) for \(x,y\). Indeed the top-degree terms of each binary product use blocks of length \(m\), and the leading native words of distinct binary products of the same length are distinct and have the same relative lexicographic order as the binary words. Triangularity therefore proves the assertion about the leaders, which are in particular Lyndon and have common length \(7m\).

All three leaders have the same prefix \(p^3\). If a proper suffix of length \(k\leq 3m\) is a prefix of any of the three leaders, it is also a proper prefix of the word supplying the suffix. This contradicts the Lyndon property. If \(k>3m\), the supplying word contains an occurrence of \(p^3\) beginning strictly inside it. In this occurrence there is at least one complete block of length \(m\) aligned to the original \(p,q\)-factorization. That block is a cyclic rotation of \(p\), so it cannot be \(q\), since \(p,q\) are distinct Lyndon words. It must be \(p\); primitivity of \(p\) forces the occurrence of \(p^3\) to begin at a block boundary. It would then yield an occurrence of \(xxx\) strictly inside one of the three binary words, a contradiction.
\end{proof}

\subsection{Descent of linear equations}

Fix \(u,v\) with \([u,v]\ne0\) and its triple \(a,b,c\). Put \(S=K\langle a,b,c\rangle\subseteq T\) and \(H=\operatorname{Lie}_K(a,b,c)\subseteq L\). Distinct words in the symbols \(a,b,c\) have distinct leaders by Lemma~\ref{lem:d348frame}, so \(S\) is freely generated by these elements as an associative algebra, and \(H\) is freely generated by them as a Lie algebra. The Poincar\'e--Birkhoff--Witt theorem, applied to an ordered vector-space basis of \(H\) extended to one of \(L\), implies
\begin{equation}\label{eq:d348pbw}
 L\cap S=H.
\end{equation}

\begin{lemma}\label{lem:d348descent}
For distinct \(s,t\in\{a,b,c\}\) and \(x,y,z\in T\),
\[
 [x,s]=[y,t]\ \Longrightarrow\ x,y\in S,\qquad
 [z,s]\in S\ \Longrightarrow\ z\in S .
\]
If the unknowns lie in \(L\), the conclusions hold with \(H\) in place of \(S\). The same assertions hold for any subset of a free generating set of a free Lie algebra and its associative envelope, in place of the triple above.
\end{lemma}

\begin{proof}
Let \(\mathcal C=\{\ell(a),\ell(b),\ell(c)\}\) and let \(\mathcal R\) be the set of nonempty words in \(E\) having neither a prefix nor a suffix in \(\mathcal C\). Each native word is either a product of words in \(\mathcal C\), or has a unique decomposition into a string of words in \(\mathcal C\), followed by a word \(w\in\mathcal R\), followed by another string of words in \(\mathcal C\). To obtain it, remove maximal such strings from the two ends. An overlap between two distinct occurrences of words in \(\mathcal C\) would contradict Lemma~\ref{lem:d348frame}. Thus the removed strings are disjoint unless the word is already a product of words in \(\mathcal C\). For the converse, adjoining strings to the ends of \(w\) cannot create an additional end occurrence across their boundary, as it would properly overlap one of the adjoined codewords. An additional occurrence entirely inside \(w\) at either end is excluded by the definition of \(\mathcal R\).

Replace each word in \(\mathcal C\) in these decompositions by the corresponding Lie polynomial \(a,b,c\), keeping \(w\) unchanged. This gives a family of associative polynomials whose leading words run through all native words exactly once. It is a basis: eliminating a leading word using the member indexed by that word involves only a finite alphabet (the letters in the original polynomial and in \(a,b,c\)) and a bounded maximal word length, and replaces it by words of shorter length or, at the same length, later lexicographic order in this finite set. Independence follows by considering a leading term in any finite sum. Hence we have a direct sum of \(S\)-bimodules
\[
 T=S\oplus\bigoplus_{w\in\mathcal R} S w S ,
\]
where \(SwS\) is a free \(S\)-bimodule on \(w\), with vector-space basis formed by \(lwr\) for words \(l,r\) in \(a,b,c\).

Project the equation \([x,s]=[y,t]\) onto one of these summands \(SwS\) for \(w\in\mathcal R\). If at least one of the two projections is nonzero, choose the smallest length \(j\) of a left coefficient word occurring in either projection. Terms from left multiplication by \(s,t\) have left coefficient length greater than \(j\). For each word \(l\) of length \(j\) the equation gives \(X_l s=Y_l t\) in \(S\), where the coefficients \(X_l,Y_l\) are the right coefficients at \(lw\) in the projections of \(x,y\). Since \(s,t\) are distinct free generators of \(S\), no word can end in both. We must have \(X_l=Y_l=0\) for every such \(l\), contrary to the choice of \(j\). This proves that the projections of \(x,y\) on all \(SwS\) vanish. The assertion \([z,s]\in S\) follows in precisely the same manner, comparing the least left coefficient length and obtaining \(Z_l s=0\), so \(Z_l=0\). Equation~\eqref{eq:d348pbw} gives the statements about the Lie subalgebra.

The proof applies unchanged when the leaders used are the distinct one-letter words of a subset of a free alphabet: no two have a proper suffix-prefix overlap.
\end{proof}

\subsection{A polynomial ring in each frame}

The following construction uses the domain predicate introduced for named generators in \cite[Section~4]{d348km2}. For the triple \(a,b,c\) of Lemma~\ref{lem:d348frame}, define
\[
 \begin{split}
 \Phi(x,y)\ \Longleftrightarrow\ \exists r,s,h\ \big(&[x,b]=[r,a]\ \land\
 [y,c]=[s,a]\\[-0.2ex]
 &{}\land\ [x,c]+[y,b]=[h,a]\big).
 \end{split}
\]
All variables are in \(L\). Put \(d(z)=[z,a]\), \(b_i=d^i(b)\), \(c_i=d^i(c)\) for \(i\geq 0\).

\begin{lemma}\label{lem:d348domain}
The pairs satisfying \(\Phi\) are exactly
\[
 \left(\alpha a+\sum_{i\geq 0} f_i b_{2i},
       \beta a+\sum_{i\geq 0} f_i c_{2i}\right),
\]
where \(\alpha,\beta,f_i\in K\) and all but finitely many of the \(f_i\) are zero.
\end{lemma}

\begin{proof}
The first two equations of \(\Phi\) and Lemma~\ref{lem:d348descent} give \(x,y,r,s\in H\). The third gives \(h\in H\). Within \(H\), apply the last assertion of Lemma~\ref{lem:d348descent} to the subalphabet \(\{a,b\}\) in the first equation and to \(\{a,c\}\) in the second, giving \(x\in\operatorname{Lie}_K(a,b)\), \(y\in\operatorname{Lie}_K(a,c)\).

Grade \(H\) by the three letter counts. Let \(x^{(k)}\) be the component of \(x\) of \(b\)-degree \(k\), allowing all \(a\)-degrees. For \(k\geq 2\), the component of the third equation of \(\Phi\) of \(b,c\)-degrees \((k,1)\) is
\[
 [x^{(k)},c]=[h^{(k,1)},a],
\]
since \([y,b]\) has \(b\)-degree one. By descent to the subalphabet \(\{a,c\}\), the element \(x^{(k)}\) belongs to \(\operatorname{Lie}_K(a,c)\); its positive \(b\)-degree forces it to vanish. Similarly \(y\) has \(c\)-degree at most one. Among bracketed monomials in the single letter \(a\), only \(a\) itself is nonzero; one containing one \(b\) and \(j\) copies of \(a\) is, up to sign, \(b_j\). Indeed, in its bracket tree, every nonzero branch not containing \(b\) consists of a single \(a\). The same holds for \(c\). Thus we have finite expansions of \(x,y\) in \(a,b_i\) and \(a,c_i\), respectively. The iterates \(b_i,c_i\) are nonzero and have distinct respective total degrees, as seen from their associative expansions.

Write \(\equiv\) for congruence modulo the linear subspace \(d(H)=[H,a]\) of \(H\). The Jacobi identity gives
\[
 d([z,w])=[d(z),w]+[z,d(w)],\qquad
 [d(z),w]\equiv-[z,d(w)].
\]
In particular, \([b_{2i},b]\equiv[b,b_{2i}]=-[b_{2i},b]\), so \([b_{2i},b]\equiv0\) in characteristic zero; likewise for \(c\).

To detect the odd iterates, consider the associative vector-space quotient \(S/[S,a]\). A basis is represented by the pure powers of \(a\) and the words starting with \(b\) or \(c\). For a word containing \(b\) or \(c\), its representative is obtained by moving its initial run of \(a\)'s to the end. Indeed the relations \(wa-aw\) identify exactly the words having the same core between their first and last non-\(a\) letters and the same total length of their initial and terminal \(a\)-runs; all placements of this total length are connected by such relations. These equivalence classes of words are disjoint, and their representatives form a basis of the quotient.

The associative expansion
\[
 b_n=\sum_{j=0}^n(-1)^j\binom{n}{j}a^jba^{n-j}
\]
shows that the coefficient of the canonical word \(ba^nb\) in the quotient image of \([b_n,b]\) is \(1-(-1)^n\): the term \(j=0\) contributes in \(b_n b\) and the term \(j=n\) contributes with a negative sign in \(b b_n\). For odd \(n\) this is nonzero. Terms with different \(n\)'s are homogeneous of different total degrees. Since \([x,b]\in d(H)\subseteq[S,a]\), the coefficients of the odd iterates in \(x\) vanish, and similarly for \(y\).

The coefficient of the canonical word \(ba^nc\) in the quotient image of \([b_n,c]\) is \(1\), since it comes from the initial term \(j=0\) in \(b_n c\), while every term from \(c b_n\) begins with \(c\). Again the total degrees for distinct \(n\) differ. Consequently the classes of \([b_n,c]\), \(n\geq0\), are linearly independent modulo \([S,a]\), hence also modulo \(d(H)\). The transfer identity gives
\[
 [c_{2i},b]\equiv-[b_{2i},c].
\]
The terms involving scalar multiples of \(a\) vanish modulo \(d(H)\). The third equation of \(\Phi\) therefore forces the two even-index coefficient sequences to agree. Conversely, for a pair with these expansions and equal sequences, the transfer identities show that each of the three required brackets or sums belongs to \(d(H)\), yielding witnesses \(r,s,h\in H\).
\end{proof}

For a guarded pair \((x,y)\), let its represented polynomial be \(f(t)=\sum_i f_i t^i\in K[t]\) using Lemma~\ref{lem:d348domain}. Every polynomial has a representative. On pairs satisfying \(\Phi\), equality of the represented polynomials is expressed by \([x-x',a]=0\): the independent iterates \(b_{2i+1}\) are of distinct total degrees with nonzero leading coefficients. Addition of represented polynomials is expressed by \([x_1+x_2-x_3,a]=0\). The polynomials \(0,1,t\) have respective representatives \((0,0)\), \((b,c)\), \((b_2,c_2)\).

Multiplication of represented polynomials is expressed by
\[
 \exists z\ \big([x_1,y_2]-[x_3,c]=[z,a]\big).
\]
For such a witness, Lemma~\ref{lem:d348descent} implies \(z\in H\). Transferring \(2j\) applications of \(d\) between the two bracket arguments gives
\[
 [b_{2i},c_{2j}]\equiv[b_{2i+2j},c]\pmod{d(H)}.
\]
The scalar-\(a\) parts of the representatives contribute only elements of \(d(H)\). Independence of the classes of \([b_n,c]\) therefore gives the equivalence between the multiplication test and the equality \(f_1f_2=f_3\) in \(K[t]\). Each operation is thus expressed using equations and existentially quantified witnesses, within any fixed frame.

\subsection{Arithmetic and the proof of Theorem~\ref{thm:d348}}

\begin{proof}[Proof of Theorem~\ref{thm:d348}]
We recall the polynomial Pell argument of Denef \cite[Section~2]{d348denef}, extending the method of Davis and Putnam \cite{d348dp}. For a field \(K\) of characteristic zero, the equations
\[
 X^2-(t^2-1)Y^2=1,\qquad X,Y\in K[t]
\]
have the property that their values \(Y(1)\) are precisely the integers embedded in \(K\). To prove this, consider the quadratic algebra
\[
 C=K[t,w]/(w^2-t^2+1).
\]
It is isomorphic to \(K[z,z^{-1}]\): one can take \(z=t+w\), \(z^{-1}=t-w\), with inverse substitutions \(t=(z+z^{-1})/2\), \(w=(z-z^{-1})/2\). The involution \(w\mapsto-w\) corresponds to \(z\mapsto z^{-1}\). A solution yields a norm-one unit \(X+wY\). The units in the Laurent polynomial ring are exactly \(\lambda z^n\) with \(n\in\mathbb Z\) and \(\lambda\in K^\times\), because the difference of highest and lowest exponents adds under multiplication. The norm condition gives \(\lambda^2=1\); thus \(\lambda=\pm1\). Subtracting the image under the involution yields
\[
 Y=\lambda\,\frac{z^n-z^{-n}}{z-z^{-1}}.
\]
For \(n>0\) the quotient on the right is the Laurent polynomial \(\sum_{j=0}^{n-1}z^{n-1-2j}\); for \(n<0\) it is the negative of the corresponding polynomial for \(-n\), and for \(n=0\) it is zero. Setting \(z=1\), hence \(t=1\), gives \(Y(1)=\lambda n\). Conversely, for any \(n\in\mathbb Z\), the element \(z^n\in C\) has a unique expression \(X+wY\) with \(X,Y\in K[t]\), satisfies the norm condition and gives \(Y(1)=n\).

Now let \(F\in\mathbb Z[X_1,\ldots,X_e]\). It has a zero in \(\mathbb Z^e\) if and only if the system over \(K[t]\)
\begin{equation}\label{eq:d348pell}
 \begin{aligned}
 X_i^2-(t^2-1)Y_i^2&=1 && (1\leq i\leq e),\\
 F(Y_1,\ldots,Y_e)&=(t-1)W
 \end{aligned}
\end{equation}
has a solution. For a solution, evaluation at \(t=1\) gives an integer tuple annihilated by \(F\). Here the characteristic-zero hypothesis ensures injectivity of the embedding \(\mathbb Z\to K\). Conversely, lift an integer zero to Pell solutions as above; the polynomial remainder theorem gives divisibility of \(F(Y_1,\ldots,Y_e)\) by \(t-1\). The solvability problem for integer polynomial equations over \(\mathbb Z\) is undecidable by the Davis--Putnam--Robinson--Matiyasevich theorem \cite{d348dpr,d348mati}.

Translate system~\eqref{eq:d348pell} into a sentence of the language of Lie rings as follows. Existentially quantify \(u,v\) and impose \([u,v]\ne0\). Form the terms \(a,b,c\) of Lemma~\ref{lem:d348frame}. For each unknown polynomial and for each intermediate value in expressing the two sides of the polynomial equations by additions and multiplications, use a pair of Lie variables satisfying \(\Phi\). Constants, equality, addition and multiplication are given by the formulas above; negative coefficients can be expressed using addition and negation. All witnesses in these formulas are existentially quantified using the same frame \(u,v\). For every admissible frame the equivalence with system~\eqref{eq:d348pell} has been proved; there exists an admissible frame because \(L\) has at least two free generators. Hence the resulting sentence, which is parameter-free and purely existential, is true in \(L\) if and only if \(F\) has an integer zero.

Negating the sentence and putting it into prenex form produces a universal sentence, effectively in \(F\). A decision procedure for the universal theory of \(L\) would thus decide solvability of arbitrary integer polynomial equations, a contradiction. Finally the theory of algebraically closed fields of characteristic zero has effective quantifier elimination, and therefore \(\operatorname{Th}(\overline{\mathbb Q})\) is decidable.
\end{proof}

\section{Regular automorphisms of binary-Lie algebras}\label{sec:kuzmin}

Kreknin \cite{kreknin1963} proved in 1963 that a Lie algebra admitting a regular automorphism of finite order is solvable. E.~N. Kuz'min asked whether the same holds for binary-Lie algebras (Problem 2.58 of \cite{dn}, recorded by 1982). A binary-Lie algebra is an algebra in which every two elements generate a Lie subalgebra \cite{grishkov1981,kuzminshestakov1995}. We use this definition, rather than the two-identity characterization for characteristic different from two. Kuz'min also studied binary-Lie algebras of characteristic two in \cite{kuzmin1998}.

An automorphism is called regular if its only fixed element is zero. For a nonassociative algebra $L$, write $L^{(0)}=L$ and $L^{(j+1)}=L^{(j)}L^{(j)}$, where the product of two subspaces denotes the linear span of their products. The algebra is solvable if $L^{(j)}=0$ for some $j$.

\begin{theorem}\label{thm:kuzmin}
There exists a countably infinite-dimensional nonsolvable binary-Lie algebra over $\mathbb F_4$ with a regular automorphism of order three. In particular, Kuz'min's question has a negative answer.
\end{theorem}

\begin{proof}
Let $k=\mathbb F_4$ and let $E$ be the ideal generated by the variables in the commutative associative algebra
\[
 R=k[X_1,X_2,\ldots]/(X_i^2:i\geq 1).
\]
We use $X_i$ also for its residue class in $R$. The ideal of relations in the polynomial algebra is spanned by precisely those monomials divisible by some $X_i^2$. Consequently the nonconstant squarefree monomials form a basis of $E$. Each of these monomials squares to zero. Since $R$ is commutative and has characteristic two, $a^2=0$ for every $a\in E$.

On the vector space $L=E\oplus E$ define a bilinear multiplication by
\[
 (a,b)(c,d)=(bd,ac),\qquad a,b,c,d\in E.
\]
The product is symmetric and alternating: $(a,b)^2=(b^2,a^2)=0$.

To verify the binary-Lie property, let $x=(a,b)$ and $y=(c,d)$ be arbitrary elements of $L$. Set
\[
 w=xy=(bd,ac),\qquad
 u=xw=(abc,abd),\qquad v=yw=(acd,bcd).
\]
The four products
\[
\begin{aligned}
 xu&=(ab^2d,a^2bc),& yu&=(abd^2,abc^2),\\
 xv&=(b^2cd,a^2cd),& yv&=(bcd^2,ac^2d)
\end{aligned}
\]
are zero because each coordinate contains a square factor. The coordinates of $wu,wv,uv$ are products of at least five factors from $a,b,c,d$; each therefore contains a square factor and vanishes. All diagonal products vanish by alternation. Hence the multiplication table on the spanning list $x,y,w,u,v$ is
\[
\begin{array}{c|ccccc}
 &x&y&w&u&v\\\hline
 x&0&w&u&0&0\\
 y&w&0&v&0&0\\
 w&u&v&0&0&0\\
 u&0&0&0&0&0\\
 v&0&0&0&0&0
\end{array}
\]
The span of $x,y,w,u,v$ is therefore a subalgebra. It equals the subalgebra generated by $x,y$ because $w,u,v$ are iterated products of $x,y$.

The Jacobiator $J(r,s,t)=(rs)t+(st)r+(tr)s$ is trilinear. On this subalgebra, every triple containing $u$ or $v$ has zero Jacobiator because these elements annihilate the subalgebra. Every triple with a repeated argument has zero Jacobiator by alternation and characteristic two. The remaining triple of spanning vectors, up to permutation, satisfies
\[
 J(x,y,w)=w^2+vx+uy=0.
\]
The Jacobiator is invariant under permutations of its arguments here, by symmetry of the product. It follows that the subalgebra generated by $x,y$ is a Lie algebra. Thus $L$ is binary-Lie.

For $m\geq 1$, let $E^m$ be the span of all $m$-fold products in the associative algebra $E$. This is precisely the span of the squarefree monomials of degrees at least $m$: products of $m$ nonconstant monomials have degree at least $m$ whenever nonzero, and each squarefree monomial of degree at least $m$ splits into $m$ nonconstant factors. In particular $E^mE^m=E^{2m}$. The product formula gives
\[
 (E^m\oplus E^m)^2=E^{2m}\oplus E^{2m}.
\]
Indeed, products of elements of $E^m\oplus0$ span $0\oplus E^{2m}$, while products of elements of $0\oplus E^m$ span $E^{2m}\oplus0$, and every product belongs to the displayed right-hand side. Inductively,
\[
 L^{(j)}=E^{2^j}\oplus E^{2^j}\qquad(j\geq0).
\]
The monomial $X_1\cdots X_{2^j}$ is nonzero, so no derived term vanishes. This proves nonsolvability. The monomial basis of $E$ is countably infinite, which gives the asserted dimension of $L$. The algebra is not a Lie algebra: the Jacobiator of $(X_1,0),(X_2,0),(0,X_3)$ equals $(X_1X_2X_3,0)\ne0$.

Write $k=\mathbb F_2[\zeta]/(\zeta^2+\zeta+1)$, so that $\zeta$ is a primitive cube root of unity. Define the $k$-linear bijection
\[
 \varphi(a,b)=(\zeta a,\zeta^2 b).
\]
It is an algebra automorphism because
\[
 \varphi(a,b)\varphi(c,d)
 = (\zeta^4bd,\zeta^2ac)
 = (\zeta bd,\zeta^2ac)
 = \varphi((a,b)(c,d)).
\]
Since $\zeta^3=1$, $\zeta\ne1$ and $\zeta^2\ne1$, the automorphism has order exactly three and has no nonzero fixed element.
\end{proof}

\section{One-sided distributivity and integrality over the center}\label{sec:378}

A unital associative ring is \emph{right distributive} (respectively, \emph{left distributive}) if the lattice of its right (respectively, left) ideals is distributive. In 1990 Tuganbaev established left distributivity for a right distributive ring algebraic over its center whose principal right ideals are projective \cite{Tuganbaev1990}. In 1993 he asked whether right distributivity and integrality over the center suffice for left distributivity \cite[Problem~3.78]{dn}. He later proved the corresponding result for the quotient by the prime radical, and in particular for semiprime rings \cite[Theorem~1]{Tuganbaev1995}. The general question was repeated in \cite[Section~2.26(6)]{Tuganbaev2000}, separately from the question for rings that are finite modules over their centers.

\begin{theorem}\label{thm:378}
There exists a unital associative ring integral over its center that is right distributive but not left distributive.
\end{theorem}

\begin{proof}
We construct a split null extension with different ramification orders in its left and right actions; see \cite[Example~3.3]{Tuganbaev2002} for a related split extension that is distributive on both sides.

\smallskip
\noindent\emph{Construction.}
Let
\[
 B=\mathbb Q[x],\qquad K=\mathbb Q(u),\qquad
 O=\mathbb Q[u]_{(u)},\qquad P=K/O.
\]
Write $v$ for the order at $u=0$, with $v(u)=1$. Define the two elements of $O$
\[
 Y=\frac{1+u}{1+u+u^2},\qquad X=uY.
\]
Both $X$ and $Y$ are nonconstant rational functions. Such a rational function $g=a(u)/b(u)$ cannot be algebraic over $\mathbb Q$: otherwise $u$ would be algebraic over $\mathbb Q(g)$, as a root of the nonzero polynomial $a(T)-gb(T)$, and hence algebraic over $\mathbb Q$. In particular, evaluation at either $X$ or $Y$ defines an injective homomorphism $B\to O$.

Give $P$ the $B$-bimodule structure
\[
 b\cdot m=b(Y)m,\qquad m\cdot b=mb(X)\quad(b\in B,\ m\in P).
\]
These actions are well defined since the multipliers belong to $O$, and commute since $O$ is commutative. The ring $A=B\oplus P$ has multiplication
\[
 (b,m)(c,n)=(bc,b(Y)n+mc(X)).
\]
Indeed, the two associations of the product of $(b,m),(c,n),(d,p)$ give
\[
 (bcd,b(Y)c(Y)p+b(Y)nd(X)+mc(X)d(X)).
\]
The identity element is $(1,0)$. The ideal $E=0\oplus P$ satisfies $E^2=0$, and the projection $\pi:A\to B$ has kernel $E$.

\smallskip
\noindent\emph{Integrality.}
Put $f(z)=z^3-z^2$. From $X=uY$ we obtain
\[
 X^2+XY+Y^2=(1+u+u^2)Y^2
 =(1+u)Y=X+Y.
\]
Hence
\[
 f(X)-f(Y)=(X-Y)(X^2+XY+Y^2-X-Y)=0.
\]
Thus $(f(x),0)$ commutes with $B\oplus 0$ and $E$, so the subring $C=\mathbb Q[f(x)]$, embedded via $b\mapsto (b,0)$, lies in the center of $A$. The relation $x^3=x^2+f(x)$ shows that $1,x,x^2$ generate $B$ as a $C$-module: multiply by $x^{j-3}$ for each $j\geq3$ and induct on $j$. They are independent over $C$: in any nontrivial sum $\sum_{i=0}^2 c_i(f(x))x^i$, the nonzero summands have highest degrees $3\deg(c_i)+i$, which are pairwise distinct.

For $b\in B$, let $g_b(T)\in C[T]$ be the characteristic polynomial of multiplication by $b$ on this free rank-three module. Applying the Cayley--Hamilton theorem to $1\in B$ yields $g_b(b)=0$. For $a=(b,m)\in A$ we have $\pi(g_b(a))=g_b(b)=0$, so $g_b(a)\in E$. Thus $g_b(a)^2=0$. Since the coefficients of $g_b$ are central, $a$ satisfies the monic polynomial $g_b(T)^2$ over $C$. This proves integrality over the center.

\smallskip
\noindent\emph{Right ideals.}
For each $n\geq0$ put $P_n=u^{-n}O/O\subseteq P$, so $P_0=0$. The quotient $O/u^nO$ is identified with $\mathbb Q[u]/(u^n)$: every polynomial not divisible by $u$ is invertible modulo $u^n$, by the Euclidean algorithm. Consequently $P_n$ has $\mathbb Q$-basis consisting of the classes of $u^{-1},\ldots,u^{-n}$. Every nonzero element $m\in P$ has a finite pole order $n$, characterized by $m\in P_n\setminus P_{n-1}$.

Since $v(X)=1$, if $m$ has pole order $n$, then
\[
 m,mX,\ldots,mX^{n-1}
\]
have pole orders $n,n-1,\ldots,1$, respectively. They are linearly independent over $\mathbb Q$ because the term of largest pole order in any nontrivial linear combination cannot cancel. They therefore form a basis of $P_n$. Moreover $b(X)\in O$ for all $b\in B$, so right multiplication by $B$ preserves $P_n$. We obtain $mB=P_n$. It follows that the right $B$-submodules of $P$ form the chain
\[
 0=P_0\subset P_1\subset P_2\subset\cdots\subset P.
\]
Indeed a nonzero submodule with bounded pole orders is $P_n$ for its largest pole order $n$, and one with unbounded pole orders contains every $P_n$. These are exactly the right ideals of $A$ contained in $E$, under the identification of $E$ with $P$.

If a right ideal $I$ of $A$ contains an element $(b,m)$ with $b\neq0$, then
\[
 (b,m)(0,q)=(0,b(Y)q)\quad(q\in P).
\]
Since $b(Y)$ is nonzero, multiplication by $b(Y)$ on $K/O$ is surjective: a preimage of $z+O$ is $z/b(Y)+O$. Hence $I$ contains $E$, and $I=\pi^{-1}(\pi(I))$. Thus the right ideals containing $E$ form a lattice isomorphic to the ideal lattice of $B$. This lattice is distributive because sums and intersections of ideals in the principal ideal domain $\mathbb Q[x]$ correspond to coordinatewise minima and maxima of prime exponents, with all exponents of the zero ideal taken to be infinite.

Every right ideal below $E$ is contained in every right ideal above $E$. To check
\[
 I\cap(J+H)=(I\cap J)+(I\cap H)
\]
for arbitrary right ideals, if all three are in one of the two intervals the equality holds there. If $J,H$ are in different intervals they are comparable, so the equality is immediate. Otherwise $J,H$ are in one interval and $I$ lies in the other; then $I$ is contained in both or contains both, and the two sides again agree. The dual distributive identity follows by the same argument with meet and join interchanged. Hence $A$ is right distributive.

\smallskip
\noindent\emph{Left ideals.}
We have
\[
 Y-1=-\frac{u^2}{1+u+u^2}.
\]
Multiplication by $Y-1$ on $P_2$ is zero. Thus for every $b\in B$, left multiplication by $b$ on $P_2$ is multiplication by the scalar $b(1)$, because $b(Y)-b(1)$ is divisible by $Y-1$ in $O$. Since $E$ acts by zero on itself, every $\mathbb Q$-subspace of $0\oplus P_2$ is a left ideal of $A$. In particular the three lines $L_1,L_2,L_3$ spanned by the classes of
\[
 u^{-1},\qquad u^{-2},\qquad u^{-1}+u^{-2},
\]
respectively, are left ideals. They are distinct, and any two span $P_2$. Therefore
\[
 L_1\cap(L_2+L_3)=L_1\ne 0
   =(L_1\cap L_2)+(L_1\cap L_3),
\]
and $A$ is not left distributive.
\end{proof}

The ring in the proof is not finite as a module over its center. If $(b,m)$ is central, commutation with $(x,0)$ gives $(X-Y)m=0$. But $X-Y=(u-1)Y$ is a unit of $O$, so $m=0$. Thus central multiplication on the $P$-component has nonnegative order at $u=0$ and cannot increase pole orders. Any finitely generated module over the center inside $A$ therefore has $P$-components of bounded pole order. The elements of $E$ have arbitrarily large pole order.

\section{Beidar's question on Jacobson radicals}\label{sec:d217}

Beidar asked whether every finitely generated domain is semiprimitive, that is, whether its Jacobson radical is zero \cite[p.~31, Problem~2.17]{dn}. The question was recorded by 1982. In 1981, Beidar constructed a two-generated prime algebra with nonnil Jacobson radical over a countable field of characteristic different from~$2$ \cite{Bei81d217}. This answered an earlier question of Amitsur. Beidar's construction uses a nontrivial idempotent and its corner, whereas Markov's related construction uses extensions by square-zero ideals \cite{Mar81d217}. Bell obtained a prime affine algebra of Gelfand--Kirillov dimension~$3$ with nonnil Jacobson radical in 2003 \cite{Bell03d217}. In 2008, Smoktunowicz discussed the scarcity of finitely generated domain examples with nonzero Jacobson radical \cite[Section~8]{Smok08d217}. We give such a domain. The first part of the construction develops the series method of \cite{D1171d217}; we also need a second series valuation and an integral localization.

Here a domain is a nonzero associative unital ring without nonzero zero divisors. Generation as a ring refers to generation by addition, subtraction, multiplication and~$1$.

\begin{theorem}\label{thm:d217}
There exists a countably infinite noncommutative local domain $A$ of characteristic zero generated by seven elements as a unital ring, with nonzero Jacobson radical $J(A)$. Moreover, $A/J(A)$ is an infinite division ring and
\[
J(A)=AtA=J(A)^2
\]
for some nonzero $t\in A$.
\end{theorem}

\subsection{Series rings and a difference equation}\label{subsec:d217-hahn}

We first recall the formal series operations in the ordered groups used below. Let $G$ be an additive subgroup of $\mathbb R$, let $F$ be a division ring, and let
$\omega:G\times G\to Z(F)^\times$ be a normalized multiplicative $2$-cocycle, where $Z(F)$ is the center of~$F$. We take series $\sum_{\eta\in G}c_\eta U_\eta$ with coefficients in~$F$ and well-ordered support, with multiplication
\[
(cU_\eta)(dU_\xi)=cd\omega(\eta,\xi)U_{\eta+\xi}.
\]
The cocycle may be trivial. If $a\ne0$, put $v(a)=\min\operatorname{supp}a$ and put $v(0)=+\infty$.

To justify multiplication, every sequence in a well-ordered set admits a nondecreasing subsequence, obtained by successively choosing a least element of the remaining tail. Applying this in each coordinate to tuples from finitely many well-ordered sets shows that their sum is well ordered: a descending sequence of sums would have a nondecreasing subsequence. It also shows that any fixed sum has finitely many decompositions into terms of those sets: from infinitely many pairwise distinct decompositions one could extract a coordinatewise nondecreasing subsequence with constant sum, forcing every coordinate to be constant, a contradiction. Thus the coefficient convolutions are finite. The cocycle identity gives associativity. For a nonzero series $a$, write $\operatorname{lc}(a)$ for the coefficient at its least exponent. The leading coefficient of a product of nonzero series is nonzero, and
\[
v(ab)=v(a)+v(b),\qquad v(a+b)\geq\min\{v(a),v(b)\}.
\]
Every nonzero monomial is invertible. Factoring out the leading monomial reduces the inversion of a general nonzero series to the inversion of $1+h$ with $v(h)>0$. The series $\sum_{n\geq0}(-h)^n$ is defined, since $nv(h)\to+\infty$: below any fixed real bound only finitely many summands have support. It is a two-sided inverse. Hence the series ring is a division ring. It is complete for sequences whose pairwise differences have values tending to $+\infty$. Indeed, below each fixed real bound the coefficients stabilize simultaneously; the resulting support is well ordered, since every nonempty subset has a least element below a bound containing one of its elements. Restricting supports to any additive subgroup of~$G$ preserves these properties. In the untwisted series ring, restricting coefficients to a division subring of~$F$ also preserves these properties.

Choose real numbers $\alpha>1$ and $\beta>0$ algebraically independent over $\mathbb Q$. Put
\[
\Gamma=\mathbb Q(X)\oplus \mathbb Q(X),\qquad
\iota(f,g)=f(\alpha)+\beta g(\alpha).
\]
This is an injective additive map into $\mathbb R$: if $g\ne0$ a relation would express $\beta$ as a rational function of $\alpha$, while if $g=0$ transcendence of $\alpha$ suffices. Order $\Gamma$ by this embedding. Multiplication of both coordinates by $X$ multiplies the real value by~$\alpha$. For $r\in\mathbb Q(X)$ denote the constant Laurent coefficient at $X=0$ by $\operatorname{ct}_0(r)$. Define
\[
\omega\big((f,g),(h,k)\big)=
2^{\operatorname{ct}_0(f(X)k(X^{-1}))}.
\]
The constant coefficient is taken after forming the product in the rational function field. Biadditivity of its exponent gives the normalized cocycle identity. In addition,
\[
\omega(X\eta,X\xi)=\omega(\eta,\xi),
\]
because the extra factors $X$ and $X^{-1}$ cancel.

We construct a countable commutative field $F$ containing
$F_0=\mathbb Q(2^r:r\in\mathbb Q)$ and an automorphism $\theta$ fixing $F_0$ such that
\begin{equation}\label{eq:d217-field-roots}
\sum_{i=0}^d c_i\theta^i(w)=0
\quad\text{has a solution } w\in F^\times
\end{equation}
whenever $d\geq1$, $c_i\in F$ and $c_0c_d\ne0$. Start with the identity automorphism of~$F_0$. At each countable field stage, adjoin for every invertible finite square matrix $M$ over that field a matrix $Y_M$ of commuting algebraically independent entries, choosing all entries independent of one another over the old field. Extend the automorphism by
$\theta(Y_M)=M Y_M$. The inverse substituting
$\theta^{-1}(Y_M)=\theta^{-1}(M^{-1})Y_M$ proves that this is an automorphism: linear changes of the matrix entries are invertible and both composed substitutions fix those entries. Take the union of countably many stages. Each is countable. For any finite tuple as in \eqref{eq:d217-field-roots}, consider the companion matrix with superdiagonal ones and last row
$(-c_0/c_d,\ldots,-c_{d-1}/c_d)$. It is invertible and occurs at a stage containing the coefficients. The first entry $w$ of any column of the corresponding $Y_M$ is nonzero; the first $d-1$ rows give successive $\theta$-iterates of~$w$, and the last row gives~\eqref{eq:d217-field-roots}.

Let $H$ be the twisted series division ring on~$\Gamma$ with coefficient field~$F$ and cocycle~$\omega$. Write its real valuation as $v_{\rm in}$, and define
\[
\sigma_0\left(\sum c_\eta U_\eta\right)
 =\sum\theta(c_\eta)U_{X\eta}.
\]
The invariance of $\omega$ proves that $\sigma_0$ is an automorphism, with $v_{\rm in}(\sigma_0^i a)=\alpha^i v_{\rm in}(a)$ for $a\ne0$. In addition to this real valuation we use a formal support filtration:
\[
\Gamma_m=\{(f,g):\operatorname{ord}_0(f)\geq m\},\qquad
H_m=\{a\in H:\operatorname{supp} a\subseteq\Gamma_m\}
\quad(m\in\mathbb Z).
\]
Here $\operatorname{ord}_0$ is Laurent order at $X=0$ with $\operatorname{ord}_0(0)=+\infty$. It is distinct from the real valuation $v_{\rm in}$. Each $\Gamma_m$ is an additive subgroup, so $H_m$ is a complete division subring; $H_{m+1}\subseteq H_m$ and $\sigma_0^i(H_m)=H_{m+i}$. Let $\pi_m:H\to H_m$ be the additive projection obtained by deleting terms outside~$\Gamma_m$. In particular,
\[
v_{\rm in}(\pi_m(a)-\pi_m(b))\geq v_{\rm in}(a-b).
\]

For $j\in\mathbb Z$, put $x_j=U_{(X^j,0)}$ and $y_j=U_{(0,X^j)}$. They are the $\sigma_0^j$-images of $x_0,y_0$. Let $C_j(a)=y_jay_j^{-1}$. The multiplication law gives
\[
C_j(U_{(f,g)})=2^{-[X^j]f}U_{(f,g)},
\]
where $[X^j]f$ is the corresponding Laurent coefficient. Thus $C_j$ fixes $H_{j+1}$ pointwise, fixes all $y_i$ and all $x_i$ with $i\ne j$, and sends $x_j$ to $x_j/2$. It preserves real values and commutes with convergent series sums.

\begin{lemma}\label{lem:d217-newton}
Fix $m\in\mathbb Z$. Suppose $a_0,\ldots,a_d\in H_m$, where $d\geq1$ and $a_0a_d\ne0$. Put
\[
L_a(u)=\sum_{i=0}^d a_i\sigma_0^i(u),\qquad
\gamma=\max_{1\leq i\leq d,\ a_i\ne0}
\frac{v_{\rm in}(a_0)-v_{\rm in}(a_i)}{\alpha^i-1}.
\]
There exists $u\in H_m^\times$ satisfying $L_a(u)=0$ and $v_{\rm in}(u)=\gamma$. For all coefficient tuples in a sufficiently small valuation neighborhood of the given tuple, the solution can be selected with the same leading monomial. The selected solutions $u,u'$ for tuples $a,a'$ in this neighborhood satisfy
\begin{equation}\label{eq:d217-root-est}
v_{\rm in}(u-u')\geq
\min_{0\leq i\leq d}
\bigl(v_{\rm in}(a_i-a_i')+\alpha^i\gamma\bigr)
-v_{\rm in}(a_0).
\end{equation}
\end{lemma}

\begin{proof}
Write $v_i=v_{\rm in}(a_i)$ and omit zero coefficients from minima. The real number $\gamma$ comes from an exponent $\eta\in\Gamma_m$: divide the difference of the leading exponents of $a_0$ and a maximizing $a_i$ by $X^i-1$, coordinate by coordinate. This divisor is a unit for the formal Laurent order at zero. At real value $\gamma$, index zero and at least one positive index minimize $v_i+\alpha^i\gamma$, with minimum $v_0+\gamma$. Above $\gamma$ index zero uniquely minimizes. Consequently
\[
v_{\rm in}(L_a(h))=v_0+v_{\rm in}(h)
\quad\text{if }h\ne0\text{ and }v_{\rm in}(h)>\gamma.
\]
If $u_*=wU_\eta$, its contribution to $L_a(u_*)$ at $v_0+\gamma$ is the sum of the tied leading coefficients. More explicitly that coefficient is
$\sum_{i\in I}c_i\theta^i(w)$ for the minimizing indices $I$, with
$c_i=\operatorname{lc}(a_i)\omega(\eta_i,X^i\eta)$ and $\eta_i$ the leading exponent of $a_i$. The coefficients at the zero and greatest tied indices are nonzero. Equation~\eqref{eq:d217-field-roots} therefore supplies $w\ne0$ such that $e=L_a(u_*)$ has value greater than $v_0+\gamma$ or is zero.

Set
\[
h_0=-a_0^{-1}e,\qquad
\mathcal L(h)=-a_0^{-1}\sum_{i=1}^d a_i\sigma_0^i(h).
\]
For $v_{\rm in}(h)>\gamma$ the inequalities $v_i+\alpha^i\gamma\geq v_0+\gamma$ imply
\[
v_{\rm in}(\mathcal L(h))-\gamma
\geq\alpha\bigl(v_{\rm in}(h)-\gamma\bigr).
\]
Every iterate belongs to $H_m$, since only nonnegative shifts occur. The series
$h=\sum_{n\geq0}\mathcal L^n(h_0)$ converges there, has value greater than $\gamma$ (or is zero), and satisfies $h=h_0+\mathcal L(h)$. Hence $u=u_*+h$ solves the equation and has value $\gamma$.

For the local assertion, restrict the coefficient tuples in $H_m^{d+1}$ so that each initially nonzero coefficient retains its entire leading monomial and each initially zero middle coefficient has value greater than $v_0+\gamma-\alpha^i\gamma$. The minimizing indices, $\gamma$ and the leading coefficient equation are then unchanged, so choose the same $u_*$. Two solutions constructed in this way share a leading monomial, hence their difference has value greater than~$\gamma$ unless it is zero. Subtract their equations to obtain
\[
L_a(u-u')=\sum_{i=0}^d(a_i'-a_i)\sigma_0^i(u').
\]
The unique-minimum identity for the left side yields~\eqref{eq:d217-root-est}.
\end{proof}

\subsection{Coding the coefficient division ring}\label{subsec:d217-inner}

A term in a variable $z\in H_0$ is a finite ring expression using $1,x_0,x_0^{-1},y_0,y_0^{-1},z$ and $\sigma_0^{\pm1}$. There are countably many terms. All values of any fixed term lie in some $H_m$ independent of $z\in H_0$, since its syntax uses only finitely many shifts. Make a countable list of the following requests, with every request recurring infinitely often:
\begin{enumerate}
\item For each term $P$, provide $P(z)^{-1}$ when $P(z)\ne0$.
\item For each $m\in\mathbb Z$ and each term $P$, provide $\pi_m(P(z))$.
\item For every $m\in\mathbb Z$ and tuple of terms $P_0,\ldots,P_d$, $d\geq1$, provide the root from Lemma~\ref{lem:d217-newton} in $H_m$ of
\[
\sum_{i=0}^d\pi_m(P_i(z))\sigma_0^i(u)=0
\]
whenever the projected endpoints are nonzero.
\end{enumerate}
At any fixed center an active request has a local selected value $b(z)$ in a single layer $H_m$, with a variation estimate
\begin{equation}\label{eq:d217-local}
v_{\rm in}(b(z)-b(z'))\geq K+\lambda v_{\rm in}(z-z')
\quad(K\in\mathbb R,\ \lambda>0)
\end{equation}
on a sufficiently small closed ball. Indeed, sums and products of terms satisfy this estimate by induction. For a product, telescope differences changing one factor at a time, bound the other factors below in value on the ball, and apply the valuation inequality for sums. A shift $\sigma_0^i$ scales the value of a difference by $\alpha^i$. In combining finitely many estimates shrink the ball so that difference values are nonnegative, and take the minimum slope. If a term is nonzero at the center, restrict the ball further to preserve its leading monomial; the identity $a^{-1}-b^{-1}=a^{-1}(b-a)b^{-1}$ gives the estimate for the inverse. Projection does not decrease the value of a difference. For root requests apply~\eqref{eq:d217-root-est} to the projected terms. An inactive request is assigned the zero function on the chosen ball.

We now find a parameter evaluating all these requests in its ordinary shift-orbit ring. For clarity, we give details of the fixed-point induction, which will be used twice. Start with $D_0=H_0$, $s_0=0$, $w_0=0$ and $\Phi_0=0$. At step $j\geq1$ suppose $\Phi_{j-1}$ is defined on $D_{j-1}$, has fixed point $w_{j-1}$ there and satisfies the gain inequality
\begin{equation}\label{eq:d217-gain}
v_{\rm in}(\Phi_{j-1}(z)-\Phi_{j-1}(z'))
\geq v_{\rm in}(z-z')+1.
\end{equation}
Choose the selector $b_j$ of the $j$-th request at $w_{j-1}$, with local layer $H_{m_j}$ and estimate~\eqref{eq:d217-local} with constants $K_j,\lambda_j$. Choose the closed ball
\[
D_j=\{z\in H_0:v_{\rm in}(z-w_{j-1})\geq s_j\}\subseteq D_{j-1},
\qquad s_j\geq\max\{j,s_{j-1}\},
\]
small enough that this selector and estimate are valid throughout it. Fix a positive integer $N_j$ with $N_j+m_j>j$ and $\alpha^{N_j}\lambda_j\geq1$. For a nonnegative integer $M_j$, set
\[
E_j(z)=y_0^{M_j}\sigma_0^{N_j}(b_j(z))x_j.
\]
The middle factor lies in $H_{j+1}$, so $E_j(z)\in H_0$. The left and right masks add $M_j\beta+\alpha^j$ to real values. Hence we may take $M_j$ so large that
\[
\begin{split}
v_{\rm in}(E_j(w_{j-1}))&\geq s_j+1,\\
v_{\rm in}(E_j(z)-E_j(z'))&\geq v_{\rm in}(z-z')+1\quad(z,z'\in D_j).
\end{split}
\]
In fact, the second left side is at least
$M_j\beta+\alpha^j+\alpha^{N_j}(K_j+\lambda_j v_{\rm in}(z-z'))$;
the slope is at least one and $M_j\beta$ can be arbitrarily large. If the selector is zero, the bounds hold with infinite value.

Let $\Phi_j=\Phi_{j-1}+E_j$ on~$D_j$. It also satisfies the gain inequality~\eqref{eq:d217-gain}; moreover its value at $w_{j-1}$ differs from $w_{j-1}$ by value at least $s_j+1$. For any $z\in D_j$, the gain inequality and this center bound prove $\Phi_j(z)\in D_j$. Iterate $\Phi_j$ starting at $w_{j-1}$. The gain increases the value of each successive difference by at least one, so the iterations converge in $D_j$ to a fixed point $w_j$. This completes the induction.

The closed balls are nested and their precisions tend to infinity. For $k>j$, $w_k\in D_{j+1}$ gives $v_{\rm in}(w_k-w_j)\geq s_{j+1}$. Thus the centers converge to an element $z_0$ in all the balls, with $v_{\rm in}(z_0-w_j)\geq s_{j+1}$. By the gain inequality and the fixed-point identity for $w_j$,
\[
v_{\rm in}(\Phi_j(z_0)-z_0)
\geq\min\{v_{\rm in}(\Phi_j(z_0)-\Phi_j(w_j)),
v_{\rm in}(w_j-z_0)\}\geq s_{j+1}.
\]
Unpacking the partial sums yields the exact identity
\begin{equation}\label{eq:d217-inner-code}
z_0=\sum_{j\geq1} y_0^{M_j}\sigma_0^{N_j}(b_j(z_0))x_j.
\end{equation}
In particular all selectors in this identity are evaluated at the same final parameter.

Define $B_0$ to be the ordinary ring generated by the $\sigma_0^\mathbb Z$-orbits of
$x_0,x_0^{-1},y_0,y_0^{-1},z_0$. We recover the summands of~\eqref{eq:d217-inner-code} in order. Suppose the first $j-1$ have been recovered; subtract them from $z_0$ and apply $-2(C_j-\operatorname{id})$. Every later summand is fixed by $C_j$, because its middle factor lies in $H_{j+1}$ and its site index differs from~$j$. The $j$-th summand is multiplied by $-2(1/2-1)=1$. Continuity of conjugation proves that the result equals $E_j(z_0)$. Multiplication by $y_0^{-M_j}$ on the left and $x_j^{-1}$ on the right, followed by $\sigma_0^{-N_j}$, recovers $b_j(z_0)$ in $B_0$. Each individual recovery uses only finitely many ring operations in the orbit ring.

For a nonzero term value $P(z_0)$, the terms $P(w_j)$ are eventually nonzero by local continuity. An inverse request for $P$ therefore occurs again with its selector active, proving that $P(z_0)^{-1}\in B_0$. Thus $B_0$ is a division ring. Likewise all projected terms are recovered. If $a_i\in B_0\cap H_m$ with nonzero endpoints, choose terms $P_i$ representing them. At $z_0$ the projections $\pi_m(P_i(z_0))$ are precisely $a_i$. At all sufficiently late centers the projected endpoints are nonzero, so the corresponding root request is eventually active and decoded in $B_0\cap H_m$. Consequently
\begin{equation}\label{eq:d217-layer-root}
\sum_{i=0}^d a_i\sigma_0^i(u)=0
\quad\text{has a nonzero solution in }B_0\cap H_m
\end{equation}
for every such tuple. The division ring $B_0$ is countable, stable under $\sigma_0^{\pm1}$, and every one of its elements belongs to some $H_m$ by its finite term expression.

\subsection{A second series ring and its integral part}\label{subsec:d217-outer}

Let $\Delta=\mathbb Q(X)$, ordered by its real embedding at~$\alpha$. We identify $\Delta$ with its real image when writing values as exponents; multiplication by $X$ on the formal field corresponds to multiplication by $\alpha$ on that image. Write its monomials as $t^\delta$ for $\delta\in\Delta$, with $t=t^1$. Form the untwisted series division ring $K=B_0((\Delta))$ with central monomials and coefficients on the left. Thus
$(b t^\delta)(c t^\epsilon)=bc t^{\delta+\epsilon}$.
Use $v$ for its real \emph{outer} valuation, so $v(b)=0$ for $b\in B_0^\times$. Extend the automorphism by
\[
\sigma\left(\sum b_\delta t^\delta\right)
 =\sum\sigma_0(b_\delta)t^{X\delta}.
\]
This is an automorphism, with $v(\sigma^i(a))=\alpha^i v(a)$ for nonzero $a$. Write $K_m$ for the series with all coefficients in $B_0\cap H_m$. These are division subrings, complete for the outer valuation: coefficients below each real bound stabilize exactly in a Cauchy sequence. No completeness of $B_0\cap H_m$ for the inner valuation is required. We have $\sigma^i(K_m)=K_{m+i}$. The conjugation $C_j$ now acts on coefficients, still fixes $K_{j+1}$, and acts on the $x_i,y_i$ as before. All these nonzero coefficient masks and their inverses have outer value zero.

For a tuple $a_0,\ldots,a_d\in K_m$ of nonzero endpoints, the analog of Lemma~\ref{lem:d217-newton}, with $v$ and $\sigma$, holds. Indeed the critical value $\gamma=\max_{i>0,a_i\ne0}(v(a_0)-v(a_i))/(\alpha^i-1)$ is in the real image of $\Delta$ by division by $X^i-1$. At this value take a monomial $u_*=b t^\gamma$. Let $I$ be the set of indices of nonzero coefficients minimizing $v(a_i)+\alpha^i\gamma$. Its tied leading coefficient equation is
$\sum_{i\in I}\operatorname{lc}(a_i)\sigma_0^i(b)=0$,
with nonzero endpoints and coefficients in $B_0\cap H_m$. Equation~\eqref{eq:d217-layer-root} supplies a nonzero $b$ in this intersection. The correction
$h_0=-a_0^{-1}L_a(u_*)$,
$\mathcal L(h)=-a_0^{-1}\sum_{i=1}^d a_i\sigma^i(h)$
has the same gain $v(\mathcal L(h))-\gamma\geq\alpha(v(h)-\gamma)$ for $v(h)>\gamma$, so $u=u_*+\sum_{n\geq0}\mathcal L^n(h_0)$ is the required root in $K_m$ of value $\gamma$. The same local estimate~\eqref{eq:d217-root-est} with $v$ follows by freezing the tied leading equation and subtracting those for the two selected solutions. All corrections use nonnegative shifts, which preserve these coefficient subrings.

Let $z$ vary in the closed subset $\{a\in K_0:v(a)\geq1\}$. Now allow rational terms, meaning finite expressions using all constants in $B_0$, all the monomials $t^\delta$ for $\delta\in\Delta$, the variable $z$, ring operations, $\sigma^{\pm1}$ and inversion of nonzero subexpressions. Such a term is defined at $z$ if all the elements inverted at that parameter are nonzero. Each defined term has values in a uniform $K_m$: all its constants and the finitely many shifted occurrences lie in some such layer, and the layer is a division subring. The set of terms is countable. At any center of definition, each rational term is defined on a sufficiently small ball and satisfies a local estimate of the form
\[
v(P(z)-P(z'))\geq K'+\lambda v(z-z')\qquad(\lambda>0).
\]
To see this, induct on the expression from its constants and shifted variable, bounding factors below in value on progressively smaller balls as in~\eqref{eq:d217-local}. At each inversion subexpression shrink the ball to fix the leading monomial of its nonzero argument, and apply the inverse-difference identity.

Form a recurring countable list of two kinds of requests:
\begin{enumerate}
\item for each rational term $P$, its value $P(z)$ whenever it is defined and has $v(P(z))\geq0$;
\item for each rational tuple $P_0,\ldots,P_d$ with $d\geq1$ and defined nonzero endpoints, the normalized root $b(z)=u(z)t^{-\gamma}$, where $u(z)$ is the selected solution for the tuple described above and has value $\gamma$.
\end{enumerate}
The normalization in the second request has value zero. For each active request at a center take a ball small enough that the request is defined, its values $b(z)$ have nonnegative valuation and its residue $b_{\rm res}$, the coefficient of $t^0$, is constant. For the first kind this follows by forcing the difference from the center value to have strictly positive value; for the second use the locally fixed leading monomial. Its normalized root has the same local variation estimate after multiplication by $t^{-\gamma}$, since $\gamma$ is fixed there. The residue belongs to $B_0\cap H_m$ for the request's layer $K_m$. Set $h(z)=b(z)-b_{\rm res}$. It has strictly positive value or is zero, and retains the estimate for $b(z)$. For an inactive request take $h=0$. Only the positive-valued remainder will be encoded.

Repeat the fixed-point induction used for~\eqref{eq:d217-inner-code} with outer valuation, starting from center zero and the initial closed domain $\{z\in K_0:v(z)\geq1\}$. At the $j$-th step choose the selector $h_j$ at the preceding fixed point $w_{j-1}$, lying in $K_{m_j}$, with difference estimate $K_j+\lambda_j v(z-z')$. Choose a nested closed ball $D_j$ centered at $w_{j-1}$, contained in the preceding ball and the selector's neighborhood, with precision
$s_j\geq\max\{1,j,s_{j-1}\}$ so large that $K_j+\lambda_js_j>0$. Since $v(h_j(w_{j-1}))$ is positive or infinite, choose a positive integer $N_j$ satisfying
\[
\begin{gathered}
N_j+m_j>j,\qquad
\alpha^{N_j}v(h_j(w_{j-1}))\geq s_j+1,\\
\alpha^{N_j}\lambda_j\geq1,\qquad
\alpha^{N_j}(K_j+\lambda_js_j)\geq s_j+1.
\end{gathered}
\]
Set $E_j(z)=\sigma^{N_j}(h_j(z))x_j$. The first factor lies in $K_{j+1}$, and the second has outer value zero. These inequalities give $v(E_j(w_{j-1}))\geq s_j+1$. For $q=v(z-z')\geq s_j$ the difference value is at least
\[
\alpha^{N_j}(K_j+\lambda_j q)
\geq s_j+1+(q-s_j)=q+1.
\]
Thus all hypotheses of the fixed-point induction hold without an additional left mask. At each stage the partial sum maps $D_j$ into itself and increases the value of differences by at least one; its iterates converge to a fixed point there. The centers converge in $K_0$ to $z_1$ belonging to all the balls with $v(z_1)\geq1$. As in the inner induction, evaluating the partial sums at this common final parameter gives the exact identity
\begin{equation}\label{eq:d217-outer-code}
z_1=\sum_{j\geq1}\sigma^{N_j}(h_j(z_1))x_j.
\end{equation}

Let $B$ be the ordinary unital ring generated by the $\sigma^\mathbb Z$-orbits of
$x_0,x_0^{-1},y_0,y_0^{-1},z_0,z_1$. It contains $B_0$, and all its elements have outer value at least zero. For~\eqref{eq:d217-outer-code}, successively subtract the previously recovered finite prefix and apply $-2(C_j-\operatorname{id})$. The same layer and site identities as for~\eqref{eq:d217-inner-code} recover the $j$-th summand exactly; then multiply on the right by $x_j^{-1}$ and apply $\sigma^{-N_j}$ to recover $h_j(z_1)$ in~$B$. All masks here are outer-value-zero coefficients known in $B_0$. For an active request its constant residue $b_{\rm res}$ is in $B_0$, and adding this recovers its full supplied value in $B$.

Define $D$ to be the division subring of $K$ generated as a division ring by $B_0$, all monomials $t^\delta$, and every $\sigma^i(z_1)$ for $i\in\mathbb Z$. It is stable under $\sigma^{\pm1}$, and each element is a defined rational term evaluated at~$z_1$.

We claim that
\begin{equation}\label{eq:d217-integral}
B=\{a\in D:v(a)\geq0\}.
\end{equation}
The inclusion from left to right holds by the values of the orbit generators. For the reverse inclusion, represent $a$ as a rational term. As the centers converge to $z_1$, all its inverse subterms are eventually defined and its value is eventually integral; indeed, if $a\ne0$ the leading monomial is eventually fixed, and if $a=0$ the differences from zero become arbitrarily high in value. Some recurring request of the first kind is therefore active and gives precisely $a$ at the final parameter. Its finite recovery puts $a$ in~$B$.

In addition, for every tuple $a_i\in D$ with $a_0a_d\ne0$ and $d\geq1$, the equation
\begin{equation}\label{eq:d217-root-D}
\sum_{i=0}^d a_i\sigma^i(u)=0
\end{equation}
has a nonzero solution in~$D$. Represent the coefficients by rational terms. Their endpoints and inverted subterms eventually remain nonzero, so a recurring request of the second kind gives the normalized root $b=u t^{-\gamma}$ in $B$. By the definition of $D$, the monomial $t^\gamma$ is in $D$, and $u=b t^\gamma$ is the original root of~\eqref{eq:d217-root-D}. The proof of~\eqref{eq:d217-integral} shows in particular that every $t^\delta$ with positive real exponent (including $t$ and $t^{1/2}$) is in the ordinary orbit ring $B$. The coefficient at exponent zero gives a surjective residue map $B\to B_0$ with kernel the elements of strictly positive value, including zero, and this map commutes with the automorphisms.

\subsection{Localization and the Jacobson radical}\label{subsec:d217-localization}

We use skew Laurent polynomials with coefficients on the left and multiplication $T b=\sigma(b)T$. Let $D(T;\sigma)$ be their skew rational division ring, constructed as follows. Laurent polynomials over $D$ embed in the division ring of skew series $\sum_{n\in\mathbb Z}a_nT^n$ with support bounded below, using $(aT^i)(bT^j)=a\sigma^i(b)T^{i+j}$. Coefficient convolutions are finite, leading terms multiply to nonzero leading terms, and factoring out the leading monomial gives inverses by a geometric series as above. Two nonzero skew polynomials $f,g$ of degrees $d,e$ admit a nonzero common right multiple: the space of polynomials of degree at most $n$ has right $D$-basis $1,T,\ldots,T^n$, and the right-linear map
\[
\{p:\deg p\leq e\}\oplus\{q:\deg q\leq d\}
\longrightarrow\{h:\deg h\leq d+e\},\quad
(p,q)\longmapsto fp-gq
\]
has nonzero kernel by dimension. Both coordinates of a nonzero kernel vector are nonzero by the domain property. Clearing Laurent powers on the right gives the same conclusion for Laurent polynomials. Thus right fractions $fg^{-1}$ with $g\ne0$ form a division subring of the skew series ring: common multiples supply common right denominators for addition; $bp=aq$ gives $a^{-1}b=qp^{-1}$ for $a,b\ne0$, which gives closure under multiplication; and inversion exchanges numerator and denominator. This subring is $D(T;\sigma)$.

Let
\[
R=B[T,T^{-1};\sigma],\qquad
I=\left\{\sum b_iT^i:v(b_i)>0\text{ for every }i\right\},\qquad
S=R\setminus I.
\]
We view $R$ inside $D(T;\sigma)$. The ideal $I$ is the kernel of coefficient reduction
$R\to B_0[T,T^{-1};\sigma_0]$,
which is surjective. The latter ring is a domain, so $S$ is multiplicatively closed, contains $1$, and excludes zero.

We show the mixed right Ore property: given $r\in R$ and $s\in S$, there are $p\in S$, $q\in R$ such that $rp=sq$. For $r=0$ take $p=1,q=0$. Otherwise choose nonzero Laurent polynomials $p,q$ over $D$ with $rp=sq$ as above. For all nonzero coefficients $c_iT^i$ of both $p$ and $q$, form
\[
\delta=\max\left\{-\frac{v(c_i)}{\alpha^i}\right\}.
\]
This belongs to the real image of $\Delta$ since multiplication by $\alpha^i$ corresponds to multiplication by $X^i$. Multiply both $p,q$ by $t^\delta$ on the right, writing the resulting polynomials as $p',q'$. The value of each new coefficient is $v(c_i)+\alpha^i\delta\geq0$; at least one is zero. Equation~\eqref{eq:d217-integral} gives $p',q'\in R$, and at least one belongs to $S$. Reducing $rp'=sq'$ modulo $I$ proves $p'\in S$: otherwise $\overline{q'}\ne0$ makes the right side nonzero while the left side is zero. If also $r\in S$, then the same argument proves $q'\in S$. This establishes the property.

Put
\[
A=\{rs^{-1}:r\in R,\ s\in S\}\subset D(T;\sigma).
\]
The mixed Ore identity makes this a subring: for common denominators of two elements of $S$ both cofactors are in $S$, and $bp=sq$ for $p\in S$ gives $s^{-1}b=qp^{-1}$, which closes products of fractions. Define
\[
\rho:A\longrightarrow B_0(T;\sigma_0),\qquad
rs^{-1}\longmapsto\overline r\,\overline s^{-1}.
\]
To verify well-definedness, if $rs^{-1}=r's'^{-1}$ take a common right multiple $sp=s'q$ with $p,q\in S$. Then $rp=r'q$, and coefficient reduction proves equality of the indicated residue fractions. Addition and multiplication use the same common-denominator identities, so $\rho$ is a homomorphism. It is surjective since every residue polynomial lifts coefficientwise and a nonzero residue denominator lifts into $S$.

Let $J=\ker\rho$. A fraction outside $J$ has numerator in $S$, and its inverse $sr^{-1}$ belongs to $A$. No element of $J$ is a unit, since its residue is zero. Thus every proper left or right ideal of $A$ is contained in $J$, which is a maximal ideal on both sides by the division quotient. Therefore $A$ is local and $J=J(A)$. The element $t$ is nonzero in the ambient division ring and has positive outer value, so $t\in J$.

We also check the radical assertion in Theorem~\ref{thm:d217}. Each of its fractions has a numerator in~$I$. For any nonzero such numerator $r$ choose an integer $k$ with $0<\alpha^k$ at most the minimum of the positive values of its nonzero coefficients. Then $t^{-\alpha^k}r\in R$ by~\eqref{eq:d217-integral}, and $t^{\alpha^k}=T^k tT^{-k}$ belongs to $AtA$. Consequently $rs^{-1}\in AtA$ for every $rs^{-1}\in J$, giving $J=AtA$. Since $t^{1/2}$ is in $B$ by~\eqref{eq:d217-integral} and has positive value, $t=(t^{1/2})^2\in J^2$, and hence $J=J^2$.

\subsection{Seven ordinary generators}\label{subsec:d217-seven}

Let $C$ be the ordinary subring of $A$ generated by $B$, $T,T^{-1}$, and the three inverses
\begin{equation}\label{eq:d217-templates}
(1-T)^{-1},\qquad(1-tT)^{-1},\qquad(1-tT^{-1})^{-1}.
\end{equation}
Their denominators belong to $S$. We will show that $s^{-1}\in C$ for every $s\in S$ and thus $A=C$.

First take $a\in B$ and $V=T^\epsilon$ for $\epsilon=\pm1$. We claim that $(1-aV)^{-1}\in C$. This is immediate for $a=0$. Otherwise put $p=v(a)\geq0$, $\lambda=\alpha^\epsilon$ and $\tau=\sigma^\epsilon$. If $p=0$ put $a_*=1$ and $q=0$; if $p>0$ choose $k\in\mathbb Z$ so that $q=\alpha^k$ lies between $p$ and $\lambda p$, and set $a_*=\sigma^k(t)=t^{\alpha^k}$. Such $k$ exists since consecutive powers of $\alpha$ have ratio $\alpha$. In both cases $a_*$ is central in $D$ and $q=v(a_*)$. For $p>0$, the inverse $(1-a_*V)^{-1}$ belongs to $C$ by conjugating the appropriate template in~\eqref{eq:d217-templates} with $T^k$. For $p=0$, use the first template if $\epsilon=1$ and $(1-T^{-1})^{-1}=-(1-T)^{-1}T$ if $\epsilon=-1$.

There is a nonzero solution $b\in D$ to
\[
a\tau(b)=ba_*.
\]
For $\epsilon=1$ this is a first-order equation of the form~\eqref{eq:d217-root-D}, since $a_*$ is central. For $\epsilon=-1$, apply $\sigma$ to obtain
$\sigma(a)b-\sigma(a_*)\sigma(b)=0$, again of that form. Taking valuations yields
\[
p+\lambda v(b)=v(b)+q,\qquad
v(b)=\frac{q-p}{\lambda-1}\in[0,p].
\]
Therefore $b$ and $c=b^{-1}a$ both belong to $B$ by~\eqref{eq:d217-integral}. The relations
\[
(1-aV)b=b(1-a_* V),\qquad bc=a
\]
give the desired identity
\[
(1-aV)^{-1}=1+b(1-a_*V)^{-1}cV.
\]
Indeed multiplying the right side by $1-aV$ on the left gives $1-aV+bcV=1$, and in the ambient division ring this is the two-sided inverse. All factors on the right belong to $C$. In particular $(T-a)^{-1}\in C$ for each $a\in B$, since $T-a=(1-aT^{-1})T$.

For $s\in S$ we may multiply it on the right by a suitable integral power of $T$ so that it becomes a polynomial
$f=\sum_{i=0}^d a_iT^i$ in $S$ with nonzero endpoints. Induct on $d$. If $d=0$, then $a_0$ has value zero, and its inverse in $D$ has value zero, so belongs to $B$. Suppose $d\geq1$. Solve~\eqref{eq:d217-root-D} and take a nonzero $u$. The equation gives
\[
fu=\sum_{i=0}^d a_i\sigma^i(u)(T^i-1)=h(T-1),
\quad h=\sum_{i=1}^d a_i\sigma^i(u)(1+\cdots+T^{i-1}),
\]
where $h$ has degree $d-1$. If $v(u)\geq0$, set $a=\sigma(u)u^{-1}\in B$, whose value is $(\alpha-1)v(u)$. Then $(T-a)u=\sigma(u)(T-1)$, so
\[
f=g(T-a),\qquad g=h\sigma(u)^{-1}.
\]
The polynomial $g=\sum_{i=0}^{d-1}g_iT^i$ has integral coefficients: comparing coefficients from the top down gives
$g_{d-1}=a_d$ and $g_{i-1}=a_i+g_i\sigma^i(a)$ for $i=d-1,\ldots,1$.

If $v(u)<0$, set $a'=u\sigma(u)^{-1}$, whose value $(1-\alpha)v(u)$ is positive, so $a'\in B$. Since $(1-a'T)u=u(1-T)$, in this case
\[
f=g(1-a'T),\qquad g=-h u^{-1}.
\]
Comparing coefficients from the bottom up gives $g_0=a_0$ and
$g_i=a_i+g_{i-1}\sigma^{i-1}(a')$ for $1\leq i\leq d-1$, again proving integrality. In both cases $g\in R$ has nonzero residue, for otherwise $f\in I$. Its degree is smaller than $d$, so its inverse lies in $C$ by induction (stripping off any initial powers of $T$ if necessary). The inverse of the right factor is already in $C$ by the preceding binomial argument. Thus $f^{-1}\in C$, and $s^{-1}\in C$. This proves the equality $A=C$.

Conjugation by $T$ induces $\sigma$ on coefficients. Hence $B$'s ordinary orbit generators become ordinary generators after adjoining $T,T^{-1}$. To obtain seven ordinary generators for $A$, put
\[
P=x_0y_0T(1-T)(1-tT)(T-t).
\]
All six factors are in $S$ by their nonzero residues, so $P^{-1}\in A$. If $P=p_1\cdots p_n$, then
\[
p_i^{-1}=(p_{i+1}\cdots p_n)P^{-1}(p_1\cdots p_{i-1}),
\]
as is verified by multiplication by $p_i$ in the ambient division ring. Applied to the six factors, this recovers $x_0^{-1},y_0^{-1},T^{-1}$, the first two template inverses and $(T-t)^{-1}$. The third template is $T(T-t)^{-1}$. Thus
\[
x_0,\quad y_0,\quad z_0,\quad z_1,\quad t,\quad T,\quad P^{-1}
\]
generate $A$ as an ordinary unital ring. It contains the central field $\mathbb Q$, since the coefficient division ring $B_0$ has characteristic zero, so it is infinite. The relation $y_0x_0=x_0y_0/2$ proves noncommutativity, and ordinary finite generation gives countability. Its quotient by $J(A)$ is the infinite division ring $B_0(T;\sigma_0)$. This proves Theorem~\ref{thm:d217}.

\begin{remark}\label{rem:d217-countable}
The construction works over any prescribed countable field $k$, with $k$ central in $A$, still with seven ordinary generators. Replace $F_0$ by the fraction field of the commutative group algebra of $(\mathbb Q,+)$ over $k$, with formal basis $q^r$ for $r\in\mathbb Q$. This group algebra is a countable domain by the least-term product rule. Replace $2^r$ everywhere by $q^r$; the formal rational exponents do not depend on the characteristic of $k$. The field tower fixes this seed, and all site conjugation factors are now $q^{-[X^j]f}$. In the inner orbit construction include the extra temporary generator $h=(q^{-1}-1)^{-1}$, and add a recurring constant-value request for every element of $k$. The decoder becomes $h(C_j-\operatorname{id})$, and all estimates and equations are unchanged. The recovered constants ensure that $B_0$, and then $A$, contain $k$ centrally. To eliminate the temporary generator let $w=x_0y_0-y_0x_0=(1-q^{-1})x_0y_0$. It is nonzero, has outer value zero, and belongs to $S$. Insert this additional factor into the product $P$ above, which still belongs to $S$. Recovering each factor inverse from $P^{-1}$ gives $w^{-1}$, and hence $h=-x_0y_0w^{-1}$. The same seven displayed elements generate the resulting algebra as an ordinary unital ring.

The radical in each construction is not finitely generated as a right ideal: if $x_1,\ldots,x_n$ were a minimal finite generating set, the equality $J=J^2$ would express $x_n$ as a sum of products of elements of $J$. Expanding the left factor of each product in these generators gives $x_n=\sum_{i=1}^n x_i j_i$ with $j_i\in J$. The element $1-j_n$ is a unit of $A$, so $x_n=\sum_{i<n}x_i j_i(1-j_n)^{-1}$, contradicting minimality. The left-ideal case follows by reversing the multiplication order. Thus $J=AtA$ is specifically two-sided generation.
\end{remark}

\section{Products of prime ideals}\label{sec:d238}
In 1970, Jategaonkar asked whether every ideal of a prime left principal ideal ring is a product of prime ideals \cite[p.~137, Problem~7]{jateg70}. The corresponding right-sided question was recorded as Problem~2.38 in \cite[p.~34]{dn}, communicated by Tuganbaev. Passing to the opposite ring interchanges the two questions: it preserves prime ideals and reverses the order of the factors. The skew polynomial construction for one-sided principal ideal domains is due to Jategaonkar \cite[Theorem~3]{jateg68}. His example in \cite[Section~4]{jateg68} concerns primary decomposition; the ideal displayed there is itself a product of prime ideals. Brungs proved a factorization theorem for right hereditary domains in which every right ideal is two-sided \cite{brungs74}. Here a prime ideal is a proper two-sided ideal $Q$ such that $AC\subseteq Q$ for two-sided ideals $A,C$ implies $A\subseteq Q$ or $C\subseteq Q$.

\begin{theorem}\label{thm:d238}
For every field $k$ there exists a right principal ideal domain $R$ over $k$ with a nonzero proper two-sided ideal $I$ which is not a finite product of prime ideals. If $k$ is countable, $R$ can be chosen countable.
\end{theorem}

\begin{proof}
We first construct a division ring $D$, an injective homomorphism $\sigma:D[t]\longrightarrow D$ with $t$ central, and a noncentral element $a\in D$ which commutes with $\sigma(D[t])$.

Let $K$ be the rational function field over $k$ in the algebraically independent variables $a_{n,j}$, where $n\geq1$ and $j\in\mathbb Z/2^n\mathbb Z$. The assignments
\[
\alpha(a_{n,j})=a_{n,j+1},\qquad \beta(a_{n,j})=a_{n+1,2j}
\]
define, respectively, an automorphism and an injective endomorphism of $K$, both fixing $k$. On every generator we have $\beta\alpha(a_{n,j})=a_{n+1,2j+2}=\alpha^2\beta(a_{n,j})$. It follows that $\beta\alpha^i=\alpha^{2i}\beta$ for every $i\in\mathbb Z$; the identity for negative powers follows by composing $\beta\alpha=\alpha^2\beta$ with the inverses of the appropriate powers of $\alpha$.

Let $L$ consist of the formal Laurent series $\sum_{i\geq N}X^ic_i$ with $c_i\in K$ and $N\in\mathbb Z$. Define multiplication by
\begin{equation}\label{eq:d238laurent}
 (X^ic)(X^jd)=X^{i+j}\alpha^j(c)d.
\end{equation}
For any fixed exponent the product involves only finitely many pairs of indices, since each series has support bounded below. For three monomials the coefficient of $X^{i+j+h}$ under either association is $\alpha^{j+h}(c)\alpha^h(d)e$. This verifies associativity of series multiplication by coefficient comparison. The identity is $X^0 1$. The lowest exponent of a product of two nonzero series is the sum of their lowest exponents, since the coefficient furnished by the two lowest monomials is nonzero. A nonzero monomial $X^n c$ has inverse $X^{-n}\alpha^{-n}(c^{-1})$ by \eqref{eq:d238laurent}. Factoring the lowest monomial from any nonzero series on the left, the other factor has the form $1+v$, where every exponent of $v$ is positive. Its inverse is $\sum_{r\geq0}(-v)^r$, which is well-defined coefficientwise since the lowest exponent of $v^r$ is at least $r$ when $v\ne0$. The two inverse identities follow by telescoping at each coefficient. Hence $L$ is a division ring.

Define $\tau:L\longrightarrow L$ by
\[
\tau\Bigl(\sum_iX^ic_i\Bigr)=\sum_iX^{2i}\beta(c_i).
\]
The distinct exponents $2i$ and injectivity of $\beta$ give injectivity of $\tau$. Its multiplicativity follows from \eqref{eq:d238laurent} and $\beta\alpha^j=\alpha^{2j}\beta$. Let $D$ be the division subring of $L$ generated by $K$ and $X$, equivalently the elements obtained from $K\cup\{X\}$ by finitely many additions, subtractions, multiplications and inversions of nonzero elements. Since $\tau(K)=\beta(K)\subseteq K$ and $\tau(X)=X^2$, we have $\tau(D)\subseteq D$.

Put $a=a_{1,0}$. It is fixed by $\alpha^2$, but not by $\alpha$. Thus $aX=X\alpha(a)\ne Xa$. Every series in $\tau(D)$ has only even exponents, and its coefficients are in the commutative field $\beta(K)$. Consequently $a$ commutes with $\tau(D)$. Moreover, $a$ is transcendental over $\beta(K)$, since none of the independent variables generating $\beta(K)$ is $a$. If $d_0,\ldots,d_m\in D$ satisfy
\[
 \sum_{j=0}^m\tau(d_j)a^j=0,
\]
then, writing $\tau(d_j)=\sum_iX^i c_{ij}$, comparison of the coefficient of each $X^i$ gives $\sum_jc_{ij}a^j=0$ with $c_{ij}\in\beta(K)$. Transcendence gives $c_{ij}=0$ for all $i,j$, so $\tau(d_j)=0$ and hence $d_j=0$ for all $j$.

Set $B=D[t]$, with $t$ central. We may therefore define an injective homomorphism
\[
 \sigma:B\longrightarrow D\subseteq B,\qquad
 \sum_jd_jt^j\longmapsto\sum_j\tau(d_j)a^j.
\]
It sends every nonzero element of $B$ to a unit of $B$, and $a$ commutes with its image. The central polynomial ring $B$ is a right principal ideal domain: in a nonzero right ideal choose a nonzero polynomial of least degree. For any polynomial in the ideal of degree at least that minimum, its highest coefficient can be removed by subtracting a right multiple of the chosen polynomial, using the inverse of its leading coefficient in $D$. Iteration leaves zero, as a nonzero remainder of smaller degree would contradict minimality.

The right ideal $U=(t-a)B$ is nonzero and proper, containing no nonzero constant by additivity of polynomial degree. It satisfies $\sigma(B)U\subseteq U$ because $t-a$ commutes with $\sigma(B)$. It is not a two-sided ideal: if it were, it would contain
\[
 X(t-a)-(t-a)X=aX-Xa\ne0,
\]
a nonzero constant.

Now define $R$ to consist of the finite polynomials $\sum_{i\geq0}z^ib_i$ with $b_i\in B$, and use the multiplication
\begin{equation}\label{eq:d238poly}
 (z^ib)(z^jc)=z^{i+j}\sigma^j(b)c.
\end{equation}
Here each iterate of $\sigma$ is taken as an endomorphism of $B$ through the inclusion $D\subseteq B$. This multiplication is associative: for three monomials the coefficient in either association is $\sigma^{j+h}(b)\sigma^h(c)e$. The identity and constant subring are those of $B$. For nonzero polynomials both the highest and the lowest exponent of their product are the sums of the corresponding exponents of the factors: in each case just one pair of terms contributes and its coefficient is nonzero by injectivity of $\sigma$ and the domain property of $B$. In particular, $R$ is a domain.

To establish right principality, let $J$ be a nonzero right ideal of $R$, and let $m$ be the least highest degree of a nonzero polynomial of $J$. The $z^m$-coefficients of the members of $J$ of degree at most $m$ (including zero) form a nonzero right ideal of $B$ under addition and right multiplication by constants. Write this ideal as $bB$, with $b\ne0$, and choose $f\in J$ of degree $m$ whose leading coefficient is $b$. Given $g\in J$ of degree $n\geq m$ and leading coefficient $c$, if $n=m$ write $c=bh$ and subtract $fh$. If $n>m$ subtract
\[
 fz^{n-m}\bigl(\sigma^{n-m}(b)\bigr)^{-1}c.
\]
The inverse exists since $\sigma(B\setminus\{0\})\subset D^\times$, and the term being subtracted has leading coefficient $c$ by \eqref{eq:d238poly}. Each subtraction yields an element of $J$ of strictly smaller degree or zero. The process terminates at zero by the choice of $m$. Thus $J=fR$, and the zero right ideal is principal as well.

Let $P=zR$. This is the kernel of the constant coefficient epimorphism $\pi:R\to B$, hence a two-sided prime ideal. Equation \eqref{eq:d238poly} gives $P^2=z^2R$. Put $I=z(t-a)R$. Since
\[
 (z(t-a))z=z^2\sigma(t-a)
\]
and $\sigma(t-a)$ is a unit, we have $P^2\subset I$. Expanding $z(t-a)$ times a general polynomial shows that its $z$-coefficient is in $U$; conversely, each element $zu$ with $u\in U$ belongs to $I$. Therefore
\[
 I=zU+P^2,\qquad P^2\subsetneq I\subsetneq P.
\]
For $b\in B$ and $u\in U$, multiplication gives $bzu=z\sigma(b)u\in zU$, and multiplication by $z$ on the left sends $zU$ into $P^2$. Since $B$ and $z$ generate $R$, this proves that $I$ is two-sided.

Suppose that $I=Q_1\cdots Q_r$ for prime ideals $Q_i$ of $R$. Each $Q_i$ contains $I$, and consequently contains $P$ by primeness and the inclusion $P^2\subset I$. For a nonzero ideal $A$ of $R$, let $o(A)$ be the least lowest exponent of its nonzero elements. For nonzero ideals $A,C$, one has $o(AC)=o(A)+o(C)$: every summand in a product has order at least this sum, and multiplying elements achieving the minima gives a nonzero element of that order. We have $o(P)=o(I)=1$. If $Q_i\supsetneq P$, then $Q_i$ contains a nonzero constant $c$, obtained by subtracting the positive-degree part of any element of $Q_i\setminus P$, so $o(Q_i)=0$. Additivity of $o$ forces exactly one factor $Q_i$ to equal $P$.

For each factor $Q_i\supsetneq P$ lying to the left of $P$, choose such a nonzero constant $c\in Q_i$. Then $cz=z\sigma(c)$ and $\sigma(c)$ is a unit. Multiplying $cz\in Q_iP$ on the right by $\sigma(c)^{-1}$ gives $z\in Q_iP$, so $Q_iP=P$. Absorbing these factors successively, without changing their order, gives $I=PH=zH$, where $H$ is the product of those factors to the right of $P$, with $H=R$ if there are none. The set of $z$-coefficients of $zH$ is $\pi(H)$, a two-sided ideal of $B$. The set of $z$-coefficients of $I$ is $U$, which is not two-sided. This contradiction proves the assertion.

If $k$ is countable, so is the rational function field $K$; the division subring $D$ generated by $K$ and $X$ is countable because it uses only finitely many operations on a countable set. The two polynomial constructions preserve countability. All the maps fix $k$ as scalars, so the entire construction is over $k$.
\end{proof}

\section{Relation modules in cohomological dimension two}\label{sec:d347}

In 1993, G.~P. Kukin asked whether a Lie algebra has cohomological dimension at most two if and only if its relation module is free (Problem 3.47 of \cite{dn}). The original formulation does not specify a quantifier over presentations. We consider the relation module of a given free presentation. A relation module is attached to a free presentation, as in the work of Ellis \cite[Section~7]{ellis1993}. For a free Lie algebra $F$ with an epimorphism $F\to L$ and kernel $N$, the relation module is $N/[N,N]$, a left $U(L)$-module, where $U(L)$ is the universal enveloping algebra. Its action is given by $f\cdot(n+[N,N])=[f,n]+[N,N]$ for $f\in F$ and $n\in N$; this action factors through $L$. The cohomological dimension of $L$ over its ground field $k$ is the projective dimension of the trivial left $U(L)$-module $k$. Harlander and Jensen constructed nonfree stably free relation modules for certain groups in \cite{hj2006}; here the relation module is a module over an enveloping algebra of a Lie algebra.

\begin{theorem}\label{thm:d347}
There exists a Lie algebra over $\mathbb Q$ of cohomological dimension two with two finite free presentations on the minimum number of generators, one having a free relation module and the other having a nonfree relation module. Thus the implication from cohomological dimension at most two to freeness of the relation module is false for a given free presentation.
\end{theorem}

Throughout this section let $k=\mathbb Q$. Let $B$ be the free Lie algebra on $y,e$, and let $L=B\rtimes kx$, with $x$ acting by the derivation determined by $[x,y]=y$ and $[x,e]=2e$. Equivalently,
\begin{equation}\label{eq:d347-three}
 L=\langle x,y,e\mid [x,y]=y,\ [x,e]=2e\rangle_{\mathrm{Lie}}.
\end{equation}
Indeed, a triple in any Lie algebra satisfying these two relations defines a homomorphism from $B$ that intertwines the given derivation with the adjoint action of the image of $x$, first on the generators and then on all Lie words. This is the universal property of the presentation in \eqref{eq:d347-three}.

\subsection{Cohomological dimension}
Put $U=U(L)$. The enveloping algebra of the free Lie algebra $B$ is $k\langle y,e\rangle$, by the universal properties of the two algebras. By the Poincar\'e--Birkhoff--Witt theorem, the elements of $U$ have unique normal forms
\[
 \sum_w a_w(x)w,\qquad a_w(x)\in k[x],
\]
where the sum is finite and $w$ ranges over words in $y,e$, including the empty word. In fact, ordering a basis of $L$ with $x$ preceding a basis of $B$ gives the vector space decomposition $U=k[x]\otimes_k U(B)$. Give $y$ weight one and $e$ weight two, and let $d(w)$ denote the sum of the weights of the letters in $w$. Then $wx=(x-d(w))w$ by induction on the length of $w$. Also, $U$ is a domain, since its associated graded algebra for the PBW filtration is the symmetric algebra of $L$.

A free resolution of the trivial left $U$-module $k$ is
\begin{equation}\label{eq:d347-resolution}
 0\longrightarrow U^2\xrightarrow{d_2}U^3\xrightarrow{d_1}U\xrightarrow{\varepsilon} k\longrightarrow0,
\end{equation}
where $\varepsilon$ is the augmentation and
\[
 d_1(a,b,c)=ax+by+ce,\qquad
 d_2(\alpha,\beta)=(-\alpha y-\beta e,\ \alpha(x-1),\ \beta(x-2)).
\]
These maps are left $U$-linear. The relations $yx=(x-1)y$ and $ex=(x-2)e$ give $d_1d_2=0$. An element in the kernel of $\varepsilon$ has its empty-word coefficient divisible by $x$, and each nonempty word ends in $y$ or $e$, so $\ker\varepsilon=Ux+Uy+Ue=\operatorname{im}d_1$. The first coordinate of $d_2$ shows that $d_2$ is injective, since words ending in $y$ and words ending in $e$ are disjoint.

If $ax+by+ce=0$, write $a=\sum_w a_w(x)w$, $b=\sum_w b_w(x)w$ and $c=\sum_w c_w(x)w$. Comparison of the coefficient of the empty word gives $a_{\varnothing}(x)x=0$. Comparison of the coefficients of $wy$ and $we$ gives, respectively,
\[
 b_w(x)=-a_{wy}(x)(x-d(w)-1),\qquad
 c_w(x)=-a_{we}(x)(x-d(w)-2).
\]
Taking $\alpha=-\sum_w a_{wy}(x)w$ and $\beta=-\sum_w a_{we}(x)w$ therefore gives $(a,b,c)=d_2(\alpha,\beta)$. This proves exactness of \eqref{eq:d347-resolution} and hence $\operatorname{cd} L\leq 2$.

To see equality, consider the one-dimensional left $U$-module $T=k$ on which $x$ acts as the identity and $y,e$ act as zero. The defining relations \eqref{eq:d347-three} hold on $T$. Applying $\operatorname{Hom}_U(-,T)$ to \eqref{eq:d347-resolution}, the last differential, under the natural identifications with powers of $T$, is $(a,b,c)\mapsto (0,-c)$. Thus $\operatorname{Ext}^2_U(k,T)\cong T\ne0$, proving $\operatorname{cd}L=2$.

\subsection{Two presentations}
For $n\geq0$ put $e_n=(\operatorname{ad}y)^n e$. The relations \eqref{eq:d347-three} and the derivation rule give $[x,e_n]=(n+2)e_n$ by induction on $n$. We first consider the generating pair
\begin{equation}\label{eq:d347-pair}
 X\longmapsto x,\qquad Y\longmapsto y+e_0+e_1.
\end{equation}
In the free Lie algebra $F$ on $X,Y$, write $D=\operatorname{ad}X$ and $r=(D-1)Y$. The images of $r$ and $Dr$ are $e_0+2e_1$ and $2e_0+6e_1$, respectively. In particular, $e_0$ and $e_1$ are in the image of $F$, as is $y$. This proves surjectivity. Define in $F$
\[
 E=(3-D)r,\quad W=\tfrac12(4-D)r,\quad Y_0=Y-W.
\]
Their images in $L$ are $e_0$, $e_0+e_1$ and $y$, respectively. We claim that the kernel $N$ of \eqref{eq:d347-pair} is generated as a Lie ideal by the two relations
\begin{equation}\label{eq:d347-relations}
 (D-2)(D-3)r=0,\qquad 2[Y_0,E]-(D-2)r=0.
\end{equation}
They hold under \eqref{eq:d347-pair}. In the quotient of $F$ by these relations, the polynomial identities
\[
 (D-2)E=-(D-2)(D-3)r,\qquad
 (D-1)Y_0=\tfrac12(D-2)(D-3)r
\]
show that $[X,E]=2E$ and $[X,Y_0]=Y_0$. The second relation in \eqref{eq:d347-relations} gives
\[
 E+[Y_0,E]=(3-D)r+\tfrac12(D-2)r=W,
\]
so $Y=Y_0+E+[Y_0,E]$. Thus \eqref{eq:d347-three} defines a map from $L$ to this quotient by $x\mapsto X$, $y\mapsto Y_0$, $e\mapsto E$. The map and the induced map from the quotient to $L$ are inverse on generators. This establishes the claim.

There is also a presentation on the pair $X\mapsto x$, $Z\mapsto y+e$. In the free Lie algebra on $X,Z$, again let $D=\operatorname{ad}X$. The sole relation is
\begin{equation}\label{eq:d347-good}
 s=(D-1)(D-2)Z=0.
\end{equation}
Indeed, in this quotient $e'=(D-1)Z$ and $y'=(2-D)Z$ satisfy $De'=2e'$, $Dy'=y'$ and $e'+y'=Z$. Their images in $L$ are $e$ and $y$. The resulting homomorphisms between the quotient and \eqref{eq:d347-three} are again inverse on generators. Since a Lie algebra generated by one element is at most one-dimensional, both of these two-generator presentations use the minimum number of generators.

The relation module of \eqref{eq:d347-good} is free of rank one. As the relation ideal is generated by $s$, its abelianization is cyclic over $U$ on $[s]$. In general, for a free Lie algebra mapping onto a Lie algebra $G$, and a left $U(G)$-module $V$, arbitrary prescribed values on the free generators extend to a derivation into $V$: the map into the semidirect product of $G$ with the abelian Lie algebra $V$ is obtained by sending each generator to its given image in $G$ and its prescribed value in $V$. For such a derivation $\delta$ the identity
\[
 \delta([f,g])=f\cdot\delta(g)-g\cdot\delta(f)
\]
holds, with the action through $G$. Its restriction to the kernel of the presentation vanishes on the derived algebra of that kernel and induces a $U(G)$-linear map on its relation module, since elements of the kernel act as zero. Apply this to the regular left $U$-module with $\delta(X)=0$, $\delta(Z)=1$. Then $\delta(s)=(x-1)(x-2)$. If $a[s]=0$ for $a\in U$, it follows that $a(x-1)(x-2)=0$. The latter product is nonzero for $a\ne0$ because $U$ is a domain. This proves freeness.

\subsection{Nonfreeness for the presentation \eqref{eq:d347-pair}}
Let $H=kx+ky$ be the two-dimensional Lie algebra with $[x,y]=y$, and let $J$ be the kernel of the epimorphism $L\to H$ that kills $e$. Then $J$ is a free Lie algebra on the $e_n$ for $n\geq0$. To see this, take the free Lie algebra $C$ on generators $c_n$ for $n\geq0$, and form $C\rtimes ky$ with the shift derivation $[y,c_n]=c_{n+1}$. The map $B\to C\rtimes ky$ sending $e$ to $c_0$ and $y$ to $y$ is surjective, as $c_n=(\operatorname{ad}y)^nc_0$. The homomorphism $C\to B$ determined by $c_n\mapsto e_n$ intertwines the shift derivation with $\operatorname{ad}y$, so it extends to a map $C\rtimes ky\to B$ inverse to the first map. The kernel of $B\to ky$ that kills $e$ is therefore free on the $e_n$, and it is exactly $J$.

Write $A=U(H)$ and $V=J/[J,J]$. The space $V$ has basis consisting of the classes of $e_n$, and identifying these classes with $t^n$ gives $V=k[t]$ with left $A$-action
\begin{equation}\label{eq:d347-actions}
 y\cdot f=tf,\qquad x\cdot f=t f'(t)+2f.
\end{equation}
Here the action of $H=L/J$ is induced by adjoints in $L$, and the two formulas follow from $[y,e_n]=e_{n+1}$ and $[x,e_n]=(n+2)e_n$.

Let $R$ be the kernel of the composite $F\to L\to H$ for the presentation \eqref{eq:d347-pair}. The ideal $R$ is generated by $r=(D-1)Y$: the quotient of $F$ by the ideal generated by $r$ is spanned by $X,Y$, since $[X,Y]=Y$ there, and maps onto the two-dimensional algebra $H$. Denote the relation module $N/[N,N]$ by $M$. Since $R/N\cong J$, we have
\begin{equation}\label{eq:d347-basechange}
 A\otimes_U M\cong M/JM\cong N/[R,N].
\end{equation}
Indeed, $A$ is the quotient of $U$ by the two-sided ideal generated by $J$, and the span $JM$ of the images of the action of $J$ is $U$-stable because $\ell(jm)=[\ell,j]m+j(\ell m)$ for $\ell\in L$, $j\in J$ and $m\in M$. The image of $JM$ in $N/[N,N]$ is precisely $[R,N]/[N,N]$.

The surjection $R\to J$ splits as a Lie homomorphism: choose lifts in $R$ of the free generators $e_n$ of $J$. If $S$ is the image of the resulting section, then $R=N\rtimes S$ and
\[
 [R,R]=[R,N]\oplus[S,S].
\]
This follows by expanding brackets in $N+S$; moreover $[R,N]\subseteq N$ and $[S,S]\subseteq S$ have zero intersection. Consequently the map to $J/[J,J]$ yields the exact sequence of left $A$-modules
\begin{equation}\label{eq:d347-exact}
 0\longrightarrow N/[R,N]\longrightarrow R/[R,R]\longrightarrow V\longrightarrow0.
\end{equation}
The actions are induced by brackets with $F$ and factor through $F/R\cong H$. For the leftmost module this follows from $[R,N]$ being defined as the span of all brackets between $R$ and $N$; the other two modules are abelianizations.

The relation module $R/[R,R]$ is free over $A$ on $[r]$. It is cyclic because $R$ is generated as a Lie ideal by $r$. Applying the preceding derivation construction to $F\to H$ with the regular left $A$-module and values $\delta(X)=0$, $\delta(Y)=1$, we have $\delta(r)=x-1$. The PBW theorem shows that $A$ is a domain, so an equality $a[r]=0$ forces $a(x-1)=0$ and hence $a=0$.

In \eqref{eq:d347-exact} the image of $[r]$ in $V=k[t]$ is $1+2t$. The sequence and \eqref{eq:d347-basechange} now identify $A\otimes_U M$ with the left ideal
\begin{equation}\label{eq:d347-ann}
 I=\{a\in A:a\cdot(1+2t)=0\}.
\end{equation}
We show that $I$ is not a free left $A$-module.

The relation $xy=yx+y$ in $A$, together with the PBW theorem, gives unique expressions $a=\sum_i a_i(y)x^i$ for $a\in A$, with $a_i(y)\in k[y]$. For $a\ne0$ let $\operatorname{ord}_x a$ denote the highest exponent of $x$ in this expression. Since $xf(y)=f(y)x+yf'(y)$ for all $f(y)\in k[y]$, moving a leftmost $x$ past a polynomial of $y$ preserves the leading coefficient in $x$. In particular the order of a product of two nonzero elements is the sum of their orders, and the leading coefficient is the product of their leading coefficients.

No nonzero element of order zero belongs to $I$, because $a(y)$ acts by multiplication by $a(t)$ on $k[t]$. The two operators
\[
 P=(x-2)(x-3),\qquad Q=(1+2y)(x-2)-2y
\]
belong to $I$: $x$ acts on $1$ and $t$ with eigenvalues $2$ and $3$, respectively, and $(x-2)\cdot(1+2t)=2t$. If $I=Ag$, then the order of $g$ must be one, since $Q$ has order one. Moreover, the leading coefficient of $g$ divides the leading coefficient $1$ of $P$ in $k[y]$. After scaling by a nonzero rational constant we may write $g=x+b(y)$ with $b(y)\in k[y]$. But by \eqref{eq:d347-actions},
\[
 (x+b(y))\cdot(1+2t)=2+6t+b(t)(1+2t),
\]
which has value $-1$ at $t=-1/2$. This contradicts $g\in I$, proving that $I$ is not principal.

Finally, use the PBW filtration $A_{\leq n}$ by total degree in $x,y$. It satisfies $\dim_k A_{\leq n}=\binom{n+2}{2}$. For any nonzero $a,b\in I$, choose $d$ with $a,b\in A_{\leq d}$. Both spaces $A_{\leq n}a$ and $A_{\leq n}b$ lie in $A_{\leq n+d}$, and because $A$ is a domain both have dimension $\binom{n+2}{2}$. For sufficiently large $n$,
\[
 2\binom{n+2}{2}>\binom{n+d+2}{2}.
\]
Thus these spaces have a nonzero intersection, giving a nontrivial left $A$-linear relation between $a$ and $b$. A free basis for the nonzero ideal $I$ could therefore contain only one element, which would make $I$ principal. Hence $I$ is not free. Scalar extension of a free $U$-module to $A$ is free over $A$, so \eqref{eq:d347-ann} implies that $M$ is not free over $U$. This completes the proof of Theorem~\ref{thm:d347}.

\end{document}